\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.05in]{geometry}
\usepackage{enumitem,booktabs,array}
\usepackage{needspace}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdftitle={Galois groups of Taylor polynomials: prescriptions and arithmetic families},
  pdfauthor={Khai-Hoan Nguyen-Dang}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\newtheorem{corollary}[proposition]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[proposition]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[proposition]{Remark}
\makeatletter
\let\c@subsection\c@proposition
\makeatother
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Sn}{\mathfrak S}
\newcommand{\An}{\mathfrak A}

\newcommand{\F}{\mathbb F}
\newcommand{\ind}{\mathbf 1}

\title[Galois groups of Taylor polynomials]
{Galois groups of Taylor polynomials:\\
prescriptions and arithmetic families}
\author{Khai-Hoan Nguyen-Dang}
\address{Morningside Center of Mathematics, Chinese Academy of Sciences,
Beijing, China}
\date{24 October 2026}
\subjclass[2020]{Primary 11R32, 12F12; Secondary 11N37, 12E05, 30C15, 03D45}
\keywords{Taylor polynomial, Galois group,
Hilbert irreducibility, Newton polygon}
\begin{document}

\begin{abstract}
Let $f_n(x)=\sum_{j=0}^n a_jx^j$ be the Taylor polynomials of
a power series with nonzero rational coefficients. We study
the proportions of degrees for which the Galois group over $\Q$
is symmetric, alternating, or neither. We prove that the set of degrees
$n\geq3$ with symmetric group can be chosen arbitrarily, even
for an entire function with positive rational coefficients whose
Taylor polynomials have distinct negative real roots. More precisely,
at each degree $n\geq3$ outside the chosen set, $f_n$ has exactly
one rational root, and the group on the other roots is the full
symmetric group.
Thus the proportions need not converge; when they do, the
proportion of other groups can be any number in $[0,1]$.
These conclusions answer negatively two questions of Katz and Rivin.
Moreover, for fixed $s\in\Q\setminus\Z$, we also give a condition on the
prime divisors of rational multipliers of the coefficients
$s/(s+j)$ that forces symmetric groups in density one.
For the Taylor polynomials of $(1-x)^{-s}$, we extend
Wei's eventual group classification to fixed number fields.
Over $\Q$, the number of exceptions to the symmetric group up to degree $X$
is $c_s\sqrt X+O_s(1)$, with an explicit constant $c_s\geq0$.

We also determine the groups of the central-binomial Taylor
polynomials in every degree and prove that every nonconstant
Catalan Taylor polynomial has symmetric group. This proves
Sun's Catalan group conjecture and his irreducible-reduction
criterion for the monic reciprocals of the central-binomial
polynomials.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}

Let
\[
 f(x)=\sum_{j\geq0}a_jx^j\in\Q[[x]],\qquad a_j\ne0,
 \qquad f_n(x)=\sum_{j=0}^na_jx^j.
\]
We study the Galois group over $\Q$ of the degree-$n$ Taylor polynomial
$f_n$ as $n$ varies. In particular, we ask how often this group
is the symmetric group $\Sn_n$, the alternating group $\An_n$,
or neither. 

The classical example is the exponential series. Schur proved
in 1930 that
\[
 E_n(x)=\sum_{j=0}^n\frac{x^j}{j!},\qquad n\geq1,
\]
has Galois group $\An_n$ when $4\mid n$ and $\Sn_n$ otherwise
\cite{Schur}. Symmetric groups therefore occur in three quarters
of the degrees and alternating groups in one quarter.
Coleman's proof \cite{Coleman} uses Newton polygons to obtain
permutations in the Galois group from the prime divisibility
of the factorial denominators. Related arguments apply to
generalized Laguerre polynomials \cite{Hajir}.

On the other hand, the geometric series gives a different example. Its Taylor
polynomial is $(x^{n+1}-1)/(x-1)$, so its splitting field is
cyclotomic and its group is abelian. For $n\geq4$ the group is
therefore neither $\Sn_n$ nor $\An_n$. In these two examples,
all three proportions converge, and the proportion of groups
of neither kind is zero or one.

Katz and Rivin \cite[Questions~1.1--1.2]{KatzRivin} ask whether
this happens for every power series with nonzero rational
coefficients. More precisely, they ask whether the three
proportions always converge and, when they all converge,
whether the third limit must be zero or one. 

Our first result answers both questions negatively. For any
set of degrees $B\subseteq\{3,4,\ldots\}$, we construct an
entire function with positive rational coefficients such that,
for $n\geq3$, its degree-$n$ Taylor polynomial has group $\Sn_n$
precisely when $n\in B$. In the remaining degrees $n\geq3$, it has one
rational root and an irreducible factor of degree $n-1$ with
group $\Sn_{n-1}$. Every Taylor polynomial has distinct negative
real roots. Thus even these restrictions on convergence, signs,
and zeros leave the set of symmetric degrees arbitrary.

We then give conditions on the prime divisors of the coefficients
that force the symmetric group to occur in density one. For
nonintegral binomial powers, an exact discriminant formula
determines the exceptional degrees and gives their asymptotic
number. For the central-binomial and Catalan generating functions,
we determine the groups in every degree over $\Q$.

\subsection{Prescribing the degrees with symmetric group}

We call $f_n$ the degree-$n$ \emph{section} of $f$. For a
polynomial $P\in F[X]$, where $F$ is a number field, write
$\Gal_F(P)$ for the group of its splitting field over $F$,
acting on its roots. If $P$ is separable of degree $n$, this
gives a subgroup of $\Sn_n$, defined up to conjugacy.
Put $G_n=\Gal_\Q(f_n)$ and
\begin{align*}
 s_f(N)&=\frac1N\#\{3\leq n\leq N:G_n=\Sn_n\},\\
 a_f(N)&=\frac1N\#\{3\leq n\leq N:G_n=\An_n\},\\
 o_f(N)&=\frac1N\#\{3\leq n\leq N:f_n\text{ is other}\}.
\end{align*}
Here a section is called \emph{other} if it has a repeated
root, or if it is separable and its group is neither $\Sn_n$
nor $\An_n$.  The first two degrees
are omitted to avoid small-degree coincidences; omitting them
does not affect any limit. When the limits exist, we denote
them by $S(f),A(f),O(f)$.

The construction also controls polynomials formed from finite
consecutive blocks of coefficients. More precisely, for $0\leq r<s$, put
\begin{equation}\label{eq:segment}
 f_{r,s}(X)=\sum_{j=r}^s a_jX^{j-r},\qquad
 K_{r,s}=\text{its splitting field over }\Q.
\end{equation}
We call $f_{r,s}$ a \emph{normalized segment}, and a
\emph{proper segment} when $r\geq1$. Normalization removes
the initial power $X^r$, so the segment has nonzero constant
term and degree $s-r$. We will require all proper segments
to have full symmetric groups. We will also require the
splitting fields to be jointly linearly disjoint: for every
finite set $I$ of the relevant pairs $(r,s)$,
\[
 \left[\prod_{(r,s)\in I}K_{r,s}:\Q\right]
   =\prod_{(r,s)\in I}[K_{r,s}:\Q],
\]
where the product of fields means their compositum in a fixed
algebraic closure. Finally, $1\oplus\Sn_{n-1}$ denotes the
subgroup of $\Sn_n$ fixing one root and permuting the other
$n-1$ roots arbitrarily.

\begin{theorem}
\label{thm:main}
Let $B\subseteq\{3,4,\ldots\}$ and let $(\varepsilon_n)_{n\geq2}$
be positive real numbers. There is an entire function
\[
 f(z)=1+z+\sum_{n\geq2}a_nz^n,\qquad a_n\in\Q_{>0},
\]
with the following properties.
\begin{enumerate}
\item We have $G_2=\Sn_2$ and, for $n\geq3$,
\begin{equation}\label{eq:pattern}
 G_n=\begin{cases}
 \Sn_n,&n\in B,\\
 1\oplus\Sn_{n-1},&n\notin B.
 \end{cases}
\end{equation}
In the second case, the unique rational root is a negative integer
and the remaining factor is irreducible of degree $n-1$.
\item For every $n\geq2$,
\begin{equation}\label{eq:bounds}
 0<a_n<\min\{\varepsilon_n,2^{-n^2}\},\qquad
 a_{n-1}^2>4a_{n-2}a_n.
\end{equation}
The function has order zero and infinitely many zeros, all simple
and negative. Every $f_{r,s}$ has $s-r$ distinct negative real zeros.
\item Every proper segment of degree at least two has full symmetric group:
\begin{equation}\label{eq:proper-segments}
 \Gal(K_{r,s}/\Q)=\Sn_{s-r}\qquad(1\leq r\leq s-2).
\end{equation}
All fields $K_{r,s}$ with $0\leq r\leq s-2$ are totally real
and jointly linearly disjoint over $\Q$.
\end{enumerate}

\end{theorem}

Moreover, if $B$ is decidable, i.e., if an algorithm decides membership at every input, and $(\varepsilon_n)$ is a uniformly computable sequence of positive real numbers, the rational coefficients can be
computed uniformly from these data.

The coefficients $a_n$, $n\geq2$, may thus be required to lie
below any prescribed positive bounds. The order of an entire
function is $\rho(f)=\limsup_{R\to\infty}\log\log M_f(R)/\log R$,
where
$M_f(R)=\max_{|z|=R}|f(z)|$.

If $B$ has natural density $\delta$, Theorem~\ref{thm:main}
gives
\[
 (S(f),A(f),O(f))=(\delta,0,1-\delta).
\]
If $B$ has no density, the symmetric and other proportions do
not converge. This proves both negative answers to Katz and
Rivin. More generally, the lower and upper limits of $s_f(N)$
can be any prescribed $0\leq\alpha\leq\beta\leq1$;
Corollary~\ref{cor:questions} describes all the subsequential
limits. The problem of characterizing all series with convergent
proportions remains open. The same frequency conclusions hold
over every number field, since only finitely many of these segment groups can
change after extending the ground field
(Corollary~\ref{cor:base-change}).

A simple example with convergent proportions is the rational function
\begin{equation}\label{eq:h2}
 h_2(x)=\frac{1+x^2}{1-x}=1+x+2x^2+2x^3+\cdots,
 \qquad (S(h_2),A(h_2),O(h_2))=(1/2,0,1/2).
\end{equation}
Its even sections have symmetric group, whereas every odd section
of degree at least three has the root $-1$
(Proposition~\ref{thm:powers2}).

\subsection{An arithmetic condition for density one}

We next consider polynomials obtained from
$\sum_{j=0}^n s x^j/(s+j)$, with fixed
$s\in\Q\setminus\Z$, by multiplying each coefficient by a
nonzero rational number. We impose a condition on the prime
factors of these multipliers: their numerators and denominators,
in lowest terms, have no prime factor larger than $n+C$,
where $C\geq0$ is fixed. The condition preserves the coefficient valuations at primes
larger than $n+C$, which are the primes used in the proof.

We state the result over a number field $F$. Let $R_F$ be the
largest rational prime ramified in $F$, with $R_\Q=1$.
The explicit integer $N(a,b,C,F)$ is defined in
\eqref{eq:explicit-threshold}. For frequencies over $F$, we
use the notation $s_{f,F}(N),a_{f,F}(N),o_{f,F}(N)$ and
$S_F(f),A_F(f),O_F(f)$, obtained by replacing $\Q$ with $F$
in the definitions above.

\begin{theorem}\label{thm:reciprocal}
Fix $s=a/b\in\Q\setminus\Z$ in lowest terms, with $b\geq2$,
and a constant $C\geq0$. For $n\geq1$, let
\[
 R_n(x)=\sum_{j=0}^n u_{n,j}\frac{s}{s+j}x^j,
 \qquad u_{n,j}\in\Q^\times.
\]
Suppose that every $u_{n,j}$ is a $p$-adic unit at every prime
$p>n+C$. Over every fixed number field $F$, the polynomial
$R_n$ is irreducible and its Galois group contains $\An_n$
for every $n\geq N(a,b,C,F)$. For every odd $n$ in this
range, its group is $\Sn_n$. Moreover, for every $\varepsilon>0$,
\begin{equation}\label{eq:reciprocalcount}
 \#\{1\leq n\leq X:\Gal_F(R_n)\ne\Sn_n\}
 \ll_{s,C,F,\varepsilon}X^{1/2+\varepsilon}.
\end{equation}
The threshold and implied constant are uniform in the multipliers.
\end{theorem}

Thus, beyond the stated threshold, the only possible groups
are $\An_n$ and $\Sn_n$, and the alternating degrees have
density zero. Allowing the multipliers to depend on $n$ is
useful when a change of variable produces a different formula
in each degree, as it will for the binomial polynomials below.
If the polynomials are sections of one series, that series has
frequency triple $(1,0,0)$ over $F$.

For example, the theorem applies to bounded nonzero integer
multiples of the coefficients of
\[
 \sum_{j\geq0}\frac{s}{(s+j)(j!)^r}x^j,
 \qquad r\in\Z_{\geq0}.
\]
Section~\ref{sec:reciprocal-examples} gives the resulting
Kummer and error-function examples, as well as extensions to
polynomial multipliers. A smaller explicit threshold for
half-integral $s$ is given in Appendix~\ref{app:half-integral}.

\subsection{Binomial and Catalan polynomials}

We consider certain polynomials to extract more information. Fix $s\in\Q\setminus\Z$. The Taylor polynomials of $(1-x)^{-s}$ are
\[
 B_{s,n}(x)=\sum_{j=0}^n\frac{(s)_j}{j!}x^j,
 \qquad (s)_0=1,\quad (s)_j=s(s+1)\cdots(s+j-1).
\]
An affine change of variable puts them in the family of
Theorem~\ref{thm:reciprocal}. Once the Galois group contains
$\An_n$, the polynomial's discriminant determines whether
the group is $\An_n$ or $\Sn_n$:
the former occurs exactly when the discriminant is a square
in the ground field. We write
$F^{\times2}=\{u^2:u\in F^\times\}$ for the nonzero squares in $F$.

With $J_n(x,y)=\sum_{j=0}^n\binom{y+j}{j}x^j$, we have
$B_{s,n}(x)=J_n(x,s-1)$. Wei \cite[Theorem~A]{WeiJacobi}
proved the eventual classification below over $\Q$, with an
effective threshold. Our statement extends it to a fixed number
field and gives an explicit exceptional count. Over $\Q$, this
count follows by residue-class counting from Wei's quadratic
parametrization \cite[Corollary~9.4]{WeiJacobi}.

\begin{theorem}\label{thm:binomial}
Fix $s=a/b\in\Q\setminus\Z$ in lowest terms, $b\geq2$,
and a number field $F$. For every $n\geq N(a,b,0,F)$,
\begin{equation}\label{eq:binomial-classification}
 \Gal_F(B_{s,n})=\begin{cases}
 \An_n,&n\text{ even and }(-1)^{n/2}a(a+bn)\in F^{\times2},\\
 \Sn_n,&\text{otherwise}.
 \end{cases}
\end{equation}
There is an explicitly computable constant $c_{s,F}\geq0$ such that
\begin{equation}\label{eq:binomialcount}
 \#\{1\leq n\leq X:\Gal_F(B_{s,n})\ne\Sn_n\}
 =c_{s,F}\sqrt X+O_{s,F}(1).
\end{equation}
The constant vanishes exactly when every sufficiently large
section has symmetric group. It is positive for every $s>0$.
In all cases, $(1-x)^{-s}$ has triple $(1,0,0)$ over $F$.
\end{theorem}

For positive nonintegral $s$, the theorem gives infinitely many alternating
degrees, although the symmetric degrees have density one.
The square-root count shows that the exponent $1/2$ in the
general exceptional bound cannot be decreased.
Formula~\eqref{eq:binomial-leading-constant} computes $c_{s,F}$
from the quadratic subfields of $F$ and finitely many congruences.
Over $\Q$, Corollary~\ref{cor:binomial-alternating} gives a closed
formula and determines exactly which negative parameters have
infinitely many alternating degrees.

Here the exponent $s$ is fixed and the degree tends to infinity.
Cullinan, Hajir, and Sell \cite[Theorem~1.1]{CullinanHajirSell}
study the Jacobi family with the degree fixed and the rational
parameter varying.
Filaseta and Moy \cite{FilasetaMoy} study the complementary
problem in which the degree is fixed and a positive integral
exponent varies. The identity \eqref{eq:jacobi-intro} also
expresses $B_{s,n}$ as a Jacobi polynomial with one parameter
depending on $n$; its derivation is given in
Section~\ref{sec:binomial} (see also~\cite{NguyenDangJacobi}).

For the central-binomial generating function $(1-4x)^{-1/2}$,
Wei \cite[Theorem~B(i), (ii), and~(iv)]{WeiJacobi} proved
irreducibility in every degree, gave the square-discriminant
criterion for every $n\geq2$, and obtained the group classification
in all sufficiently large degrees. Theorem~\ref{thm:central}
completes this classification in every degree and gives the stated
extension to number fields. This proves the group pattern observed
by Rabarison, Pazuki, and Molin
\cite[Section~4.1]{RabarisonEtAl}. It also completes Sun's criterion
for the existence of an irreducible reduction of the monic
reciprocal polynomial \cite[part~(ii)]{SunCatalan}.
Wei \cite[Remark~9.6]{WeiJacobi} proved this criterion in all
sufficiently large degrees and its necessary direction in every degree.

\begin{theorem}\label{thm:central}
Let $C_n(x)=\sum_{j=0}^n\binom{2j}{j}x^j$. For every $n\geq1$,
\begin{equation}\label{eq:central-all}
 \Gal_\Q(C_n)=\begin{cases}
 \An_n,&n=2r(r+1)\text{ for an integer }r\geq1,\\
 \Sn_n,&\text{otherwise}.
 \end{cases}
\end{equation}
Over a number field $F$, for every $n\geq R_F$,
\begin{equation}\label{eq:central-field}
 \Gal_F(C_n)=\begin{cases}
 \An_n,&n\text{ even and }(-1)^{n/2}(2n+1)\in F^{\times2},\\
 \Sn_n,&\text{otherwise}.
 \end{cases}
\end{equation}
The monic reciprocal $x^nC_n(1/x)$ is irreducible modulo some
prime if and only if $n$ is not of the form $2r(r+1)$.
In those degrees, such primes have relative natural density $1/n$.
\end{theorem}

In particular, in the exceptional degrees $2r(r+1)$ the monic
reciprocal is irreducible over $\Q$ but reducible modulo every
prime. The exceptional degrees come from the square condition
on the discriminant. The proof of alternating containment uses
the uniform criterion together with explicit arguments for the
remaining small degrees.

The Catalan numbers $c_j=\binom{2j}{j}/(j+1)$ have generating
function $(1-\sqrt{1-4x})/(2x)$. Seki
\cite[Theorem~1.1]{Seki} proved that every nonconstant Taylor
polynomial of this function is irreducible over $\Q$.
We use his theorem to determine the full Galois group, as
conjectured by Sun \cite[part~(i)]{SunCatalan}.

\begin{theorem}\label{thm:catalan}
For every $n\geq1$, the polynomial
\[
 P_n(x)=\sum_{j=0}^n c_jx^j
\]
has Galois group $\Sn_n$ over $\Q$.
For every number field $F$,
\[
 \Gal_F(P_n)=\Sn_n\qquad
 \bigl(n\geq R_F\bigr).
\]
In particular, $(1-\sqrt{1-4x})/(2x)$ has triple $(1,0,0)$ over $F$.
\end{theorem}

Both the central-binomial and Catalan generating functions are
algebraic of degree two. Their Taylor polynomials nevertheless
have the full symmetric group over $\Q$, apart from the explicit
alternating degrees in Theorem~\ref{thm:central}.
Sun's additional bound $n^2+n+5$ for the least prime at which
the monic reciprocal $x^nP_n(1/x)$ has irreducible reduction
remains open.

\subsection{Methods and further results}

The construction in Theorem~\ref{thm:main} chooses one
coefficient at a time. Reversing the next Taylor polynomial gives
\begin{equation}\label{eq:induction-identities}
 X^nf_n(1/X)=g_n(X)+a_n,\qquad
 g_n(X)=\sum_{j=0}^{n-1}a_jX^{n-j}.
\end{equation}
The coefficients already chosen determine $g_n$, while $a_n$
is now a constant parameter. We arrange that the relevant
polynomials have simple critical points and distinct critical
values, with no critical value shared by two of them. A
simultaneous version of the linear perturbation argument in
\cite[Theorem~13]{Brink} preserves these conditions outside a
finite set of choices. These conditions give the full product
of the symmetric groups before specialization. Hilbert
irreducibility then gives the
required groups for all segments ending at the new degree and
makes their splitting fields disjoint from the preceding fields.
Adjoining one root before specialization gives the alternative
with one rational root. The specializations can be made small
and positive, so Hutchinson's coefficient inequalities
\cite{Hutchinson} give the assertions about real zeros.

The simultaneous control of proper segments is related to the
conjecture of Bary-Soroker and Ben-Porath
\cite[Conjecture~1]{BarySorokerBenPorath} for proper segments of
the exponential series. They prove simultaneous probabilistic
results, and Weinbaum \cite[Theorem~1.1]{Weinbaum} proves
density-one symmetry for each fixed positive shift. The
all-degree problem for proper segments of the fixed exponential
series remains open. Earlier questions about irreducibility of Taylor
polynomials arose in Katz's 2009 Princeton course; see
\cite[Introduction]{ChambertLoir}. Chambert-Loir also constructs
sections with highly multiple roots \cite[Example~3.7]{ChambertLoir}.

For Theorem~\ref{thm:reciprocal}, suitable primes larger than
the degree give a Newton polygon with two primitive edges.
The corresponding local factors have degrees $j$ and $n-j$,
and inertia supplies a permutation with these two cycles.
Using several such primes forces irreducibility and excludes
partitions of the roots into nontrivial Galois blocks.
M\"uller's classification \cite[Theorem~3.3]{Muller} then gives
containment of $\An_n$; this step uses the classification of
finite simple groups. For the binomial family, this is the
prime-witness strategy of Wei
\cite[Proposition~2.1, Lemma~6.1, and Sections~8--9]{WeiJacobi}.
Here it applies uniformly to the admissible coefficient multipliers.
In even degree, the local discriminant
square class at the chosen primes is independent of the
allowed multipliers.
Heath--Brown's quadratic large sieve \cite{HeathBrown} bounds
the number of degrees in which the discriminant can be a square
in the fixed number field.
For binomial polynomials, the exact discriminant formula reduces
the exceptional count to quadratic congruences.

The Catalan proof begins with the transitivity supplied by
Seki's irreducibility theorem. In sufficiently large degree,
local inertia rules out all
possible block systems except a partition into two blocks.
We extend Seki's trace argument from rational factors to possible
Galois blocks. The resulting congruences and size bounds force
the sums of roots in the two blocks to be distinct rational integers,
which is incompatible with transitivity. The classical
Jordan--Marggraff theorem \cite[Theorem~A]{LevingstonTaylor}
then gives the required alternating containment, and an odd
inertia permutation gives the symmetric group. 

There are also examples with constant term $1$ and all other
coefficients in $\{1,\ldots,35\}$.
Proposition~\ref{thm:bounded-oscillation} gives, after any finite
choice of these coefficients, a computable continuation for which
$o_f(N)$ has lower limit zero and upper limit one.
The proof combines a random-polynomial estimate from
\cite[Theorems~1(a) and~6]{BarySorokerEtAl} with extensions
having many cyclotomic factors. Section~\ref{sec:consequences}
gives criteria for convergence and shows that convergence
cannot be decided uniformly from a program for the rational
coefficients. It also gives a finite test when the Galois
labels themselves are generated by an automaton.

\subsection*{Organization}
Section~\ref{sec:preliminaries} proves Theorem~\ref{thm:main}
and the bounded-coefficient constructions.
Section~\ref{sec:arithmetic} gives the local Galois criteria.
Section~\ref{sec:binomial} proves Theorems~\ref{thm:reciprocal},
\ref{thm:binomial}, and~\ref{thm:central};
Section~\ref{sec:catalan} proves Theorem~\ref{thm:catalan}.
Section~\ref{sec:rational} treats further rational and classical
families, and Section~\ref{sec:consequences} develops the
frequency and computability consequences. The remaining
questions are collected in Section~\ref{sec:scope}.
Appendix~\ref{sec:explicit} proves the explicit prime estimates.

\subsection*{Acknowledgements}
I thank Nicholas M.~Katz and Igor Rivin for posing the questions
that motivated this work and for encouragement. I am especially
grateful to Nicholas M.~Katz for suggesting the rational families
$(1+Nx^k)/(1-x)$, for his observation on prime constant terms and his
suggestion to use primitivity, and for helpful comments on the
presentation.
I also thank Zhi-Wei Sun for bringing Dongsheng Wei's work
to my attention.

\subsection*{AI Declaration}
OpenAI's ChatGPT was used in the preparation and revision of this paper to assist with mathematical arguments and to prepare and run exact-arithmetic code for the finite certificates.
The October 2026 revisions used GPT-6 Astra Pro. Responsibility for the
mathematical claims, references, and final text rests with the author.

\section{Prescribing all sections and segments}
\label{sec:preliminaries}

\subsection{Specialization and simultaneous covers}

A polynomial $g$ of degree $d\geq2$ is \emph{Morse} if $g'$
has $d-1$ distinct zeros and $g$ takes distinct values at them.
A finite extension $L/\Q(T)$ is \emph{regular over $\Q$} if
$L\cap\overline\Q=\Q$, in an algebraic closure containing both fields.
The following specialization lemma will be applied to products of
polynomials, so its formulation allows reducible polynomials.

\begin{lemma}\label{lem:hilbert}
Let $P(X,U)\in\Q(U)[X]$ be monic and separable, possibly reducible,
and suppose that
its splitting field over $\Q(U)$ is regular over $\Q$, with group $G$.
Let $E/\Q$ be a finite extension. There are arbitrarily large positive
integers $u$ for which $P(X,u)$ is defined and separable, has Galois
group $G$ in its given action on the roots, and has splitting field
linearly disjoint from $E$ over $\Q$. Any prescribed finite set of
values of $u$ may also be excluded.
\end{lemma}

\begin{proof}
Let $L$ be the splitting field of $P$ over $\Q(U)$, and let
$E^*/\Q$ be a Galois closure of $E/\Q$. Regularity gives
\[
 \Gal(LE^*/\Q(U))
       =G\times\Gal(E^*/\Q).
\]
After removing finitely many parameter values, the normalization
of the parameter line in $LE^*$ is a finite \emph{\'etale} Galois
cover. At a rational parameter $u$, each residue field of its
fibre is a copy of $L_uE^*$, where $L_u$ is the splitting field
of $P(X,u)$. The specialization theorem for Galois covers
\cite[Proposition~3.3.1]{Serre} shows that, outside a thin subset
of $\Q$, the fibre is a single field of the full generic degree.
Hence
\[
 [L_uE^*:\Q]=|G|[E^*:\Q].
\]
The specialization action on the roots identifies
$\Gal(L_u/\Q)$ with a subgroup of $G$. The equality of degrees
therefore forces this subgroup to be all of $G$ and makes $L_u$
linearly disjoint from $E^*$, hence from $E$.
This is the disjointness argument of
\cite[Proposition~3.3.3]{Serre}; it uses the splitting-field cover
and does not require $P$ to be irreducible.

Include the poles of the coefficients, the zeros of the discriminant,
and the prescribed finite excluded set among the exceptional values.
By the integral thin-set estimate
\cite[Theorem~3.4.4]{Serre}, the exceptional integers in $[-H,H]$
number $O(H^{1/2}\log H)$. Thus arbitrarily large positive
integers satisfy all the required conditions.
\end{proof}

The next lemma makes the induction possible: the conditions for
the next degree exclude only finitely many values of the new
coefficient. Its one-polynomial form appears in the proof of
\cite[Theorem~13]{Brink}.

\begin{lemma}\label{lem:morse}
Let $\ell\geq1$, and let $h_1,\ldots,h_\ell\in\C[X]$ be pairwise distinct polynomials
of degrees at least two. For all but finitely many $c\in\C$, the
polynomials $h_i(X)+cX$ are Morse and their sets of critical
values are pairwise disjoint.
\end{lemma}

\begin{proof}
A repeated critical point for the $i$th polynomial satisfies
$h_i''(x)=0$ and $c=-h_i'(x)$. These equations exclude only
finitely many values of $c$. On a small disk avoiding them,
label all critical points holomorphically as $\xi_{i,j}(c)$,
and write
\[
 v_{i,j}(c)=h_i(\xi_{i,j}(c))+c\xi_{i,j}(c).
\]
Since $h_i'(\xi_{i,j}(c))+c=0$, differentiation gives
\[
 v_{i,j}'(c)=\xi_{i,j}(c).
\]
Two critical values of the same polynomial cannot agree
identically, because their derivatives are distinct critical
points. Suppose that critical values belonging to $h_i$ and
$h_k$, with $i\ne k$, agree identically. Their critical points
then agree as a holomorphic function $\xi(c)$. If $h_i'-h_k'$
is nonzero, $\xi(c)$ takes values in its finite zero set and
is constant, contradicting $h_i'(\xi(c))+c=0$.
If $h_i'=h_k'$, the polynomial $h_i-h_k$ is a nonzero constant,
which also prevents the critical values from agreeing.
Hence no two of these critical-value functions agree identically.
Their finitely many pairwise differences have a product which
is not identically zero. There is consequently a parameter on
the disk for which all critical values are distinct.

For a global finite exceptional set, consider
\[
 D(c,Y)=\prod_{i=1}^{\ell}
 \Res_X\bigl(h_i'(X)+c,\,h_i(X)+cX-Y\bigr).
\]
Its leading coefficient in $Y$ is nonzero and independent of $c$.
Away from the already excluded parameters, its roots are all
the critical values under consideration. The preceding argument
shows that $\Disc_Y D(c,Y)$ is a nonzero polynomial in $c$.
Its zeros, together with the repeated-critical-point parameters,
give the required finite set. A polynomial of degree one in $Y$
has discriminant~$1$, so that case causes no exception.
\end{proof}

Disjoint critical-value sets make the symmetric groups of the
individual covers independent. The same independence remains after
one root of one polynomial is adjoined to the base field.

\begin{lemma}\label{lem:two-groups}
Let $g_0,\ldots,g_k\in\Q[X]$ be pairwise distinct Morse
polynomials, with degrees $d_i\geq2$ and leading coefficients
$b_i$. Suppose their sets of finite critical values are pairwise
disjoint.
\begin{enumerate}
\item The common splitting field of the polynomials $g_i(X)+T$
over $\Q(T)$ is regular over $\Q$ and has group
\begin{equation}\label{eq:generic-product}
 \prod_{i=0}^k\Sn_{d_i}
\end{equation}
in its action on their respective root sets.
\item For an independent variable $R$, put
\begin{equation}\label{eq:quotient}
 Q_{g_0}(X,R)=\frac{g_0(X)-g_0(R)}{X-R}.
\end{equation}
The common splitting field over $\Q(R)$ of
\[
 Q_{g_0}(X,R),\qquad
 g_i(X)-g_0(R)\quad(1\leq i\leq k)
\]
is regular over $\Q$ and has group
\begin{equation}\label{eq:stabilizer-product}
 \Sn_{d_0-1}\times\prod_{i=1}^k\Sn_{d_i}
\end{equation}
in the natural action on each displayed factor. In particular,
each factor is irreducible over $\Q(R)$.
\end{enumerate}
Dividing the respective polynomials by $b_i$ makes them monic
without changing any of these assertions.
\end{lemma}

\begin{proof}
The polynomials $g_i(X)+T$ are separable over $\Q(T)$ and have
pairwise disjoint root sets. Indeed, a common root for $i\ne j$
would be algebraic over $\Q$, as a root of the nonzero polynomial
$g_i-g_j$, and would then force $T$ to be algebraic.

For a single polynomial, part~(i) is Hilbert's theorem
\cite[Theorem~4.4.1]{Serre}. The map
$g_i:\mathbb P^1_\C\to\mathbb P^1_\C$ has distinct finite
branch values, each with one simple ramification point. The
corresponding branch permutations are transpositions. They generate
the geometric monodromy group: the permutation around infinity is
the inverse of their product. The cover is connected, so this group
is transitive. A transitive group generated by transpositions is
the full symmetric group: the graph joining the two letters of
each generating transposition is connected, and its edge
transpositions generate all permutations.

Let $H$ be the geometric group of the common splitting field.
It embeds in the product in \eqref{eq:generic-product} and projects
onto each factor. The finite branch values in the $T$-line are the
negatives of the critical values of the $g_i$. A small loop around
one belonging only to $g_i$ gives a transposition in the
$i$th factor and the identity in every other factor, since the
branch sets are disjoint. Conjugating this element by $H$
gives all transpositions in the $i$th factor. Thus $H$ contains
each full factor and equals their product. The arithmetic
group is contained in the same product and contains $H$, so it
equals $H$. Its quotient by the geometric group is the Galois
group of the constant field over $\Q$; that field is therefore
$\Q$. This proves both the group assertion and regularity.

Let $L$ be the common splitting field and let $\alpha$ be a
root of $g_0(X)+T$. Its stabilizer in the product is
\eqref{eq:stabilizer-product}, and its fixed field is
\[
 \Q(T)(\alpha)=\Q(\alpha),\qquad T=-g_0(\alpha).
\]
Here $\alpha$ is transcendental over $\Q$. Identify this fixed
field with $\Q(R)$ by sending $\alpha$ to $R$. The other roots
of $g_0(X)+T$ become the roots of $Q_{g_0}(X,R)$, and the
remaining root sets become those of $g_i(X)-g_0(R)$.
Together they generate $L$ over $\Q(R)$. The stabilizer acts
transitively on each set as the asserted symmetric group,
proving (ii). The identity $L\cap\overline\Q=\Q$ also proves
regularity over this larger base field. The displayed factors remain
separable and have disjoint root sets, since they are obtained by
extending the base field and removing the root~$\alpha$.
\end{proof}

\subsection{Real zeros}

The analytic condition in the main theorem is a strict form of
Hutchinson's criterion \cite{Hutchinson}; see also the discussion in
\cite[\S1]{KostovShapiro}. We include a proof to record simplicity
and the finite-segment assertion explicitly.

\begin{lemma}\label{lem:hutchinson}
Let $a_j>0$ for all $j\geq0$, and suppose
\begin{equation}\label{eq:hutchinson}
 a_j^2>4a_{j-1}a_{j+1}\qquad(j\geq1).
\end{equation}
Then $f(z)=\sum_{j\geq0}a_jz^j$ is entire of order zero.
Every nonconstant normalized finite segment $f_{r,s}$ has only
simple negative real zeros. The function $f$ has infinitely many
zeros, all simple and negative. The same conclusions hold for every
coefficient shift $\sum_{j\geq0}a_{r+j}z^j$.
\end{lemma}

\begin{proof}
Put $r_k=a_{k-1}/a_k$ for $k\geq1$. The assumption is
$r_{k+1}>4r_k$, whence
\begin{equation}\label{eq:hutchinson-bound}
 a_n\leq a_0r_1^{-n}4^{-n(n-1)/2}.
\end{equation}
This proves entire convergence and, by completing the square in
the exponent of the majorant, gives
$\log M_f(R)=O((\log R)^2)$ as $R\to\infty$. Thus $\rho(f)=0$.

Set $x_k=2r_k$ and $x_0=0$. Fix $N\geq k\geq1$.
In the sum for $f_N(-x_k)$, divide by $(-1)^ka_kx_k^k$.
On either side of the term with index $k$, the terms alternate
and their absolute values strictly decrease as one moves away
from that index. The first absolute value on the left is
$r_k/x_k=1/2$; on the right it is
$x_k/r_{k+1}<1/2$, if that side is present. An alternating sum
starting with a negative term and decreasing in absolute value
is bounded below by its first term. Consequently
\begin{equation}\label{eq:alternating-signs}
 \frac{(-1)^k f_N(-x_k)}{a_kx_k^k}
 \geq 1-\frac12-\frac{x_k}{r_{k+1}}>0,
\end{equation}
where omitting the last term only improves the estimate when $k=N$.
Since $f_N(0)>0$, there is a root in each of the $N$ disjoint
intervals
\[
 (-x_k,-x_{k-1})\qquad(1\leq k\leq N).
\]
The degree is $N$, so these are all the roots and each is simple.
The same argument applies to a finite consecutive sequence
$a_r,\ldots,a_s$, proving the assertion for $f_{r,s}$.

The estimate \eqref{eq:alternating-signs} also holds with $f$ in
place of $f_N$, either by absolute convergence of the alternating
sums or by taking $N\to\infty$. Thus $f$ has at least one zero
in each displayed interval. Hurwitz's theorem, applied off the
nonpositive real axis, excludes nonreal zeros, and $f(0)=a_0>0$.
There can be at most one zero, counted with multiplicity, in any
one of these intervals. Otherwise choose a small rectangle around
two zeros, counted with multiplicity, whose closure has real part
inside that interval and whose boundary contains no zero of $f$.
Local uniform convergence and Rouch\'e's theorem would force
$f_N$ to have at least two zeros in the rectangle for large $N$,
contrary to what was just proved. Finally, $x_k\to\infty$ and
$f(-x_k)\ne0$, so these intervals contain every zero of $f$.
Reindexing the coefficients gives the assertion for every shift.
\end{proof}

The entire functions in Theorem~\ref{thm:main} are locally uniform
limits of polynomials with positive coefficients and negative real
zeros. They therefore belong to the Laguerre--P\'olya class of
type~I and are section-hyperbolic in the terminology of
\cite{KostovShapiro}.

\subsection{Main construction}
\label{sec:construction}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Set $a_0=a_1=1$. At stage $n\geq2$, the coefficients
$a_0,\ldots,a_{n-1}$ have been chosen. For $0\leq r<n$, put
\begin{equation}\label{eq:all-reversals}
 g_{r,n}(X)=\sum_{j=r}^{n-1}a_jX^{n-j}.
\end{equation}
Thus $g_{0,n}=g_n$, and choosing $a_n=t$ gives
\begin{equation}\label{eq:all-identities}
 X^{n-r}f_{r,n}(1/X)=g_{r,n}(X)+t,\qquad
 g_{r,n+1}(X)=Xg_{r,n}(X)+tX.
\end{equation}
We maintain the following condition: the polynomials
$g_{r,n}$ for $0\leq r\leq n-2$ are Morse, and their
critical-value sets are pairwise disjoint. At $n=2$ this
holds because the only polynomial is $g_{0,2}=X^2+X$.

Let $E$ be the compositum of all fields $K_{r,s}$ with
$s<n$ and $0\leq r\leq s-2$, taking $E=\Q$ when $n=2$.
Set
\begin{equation}\label{eq:stage-bound}
 \eta_n=\min\left\{\varepsilon_n,2^{-n^2},
                  \frac{a_{n-1}^2}{4a_{n-2}}\right\}>0.
\end{equation}
For $0\leq r\leq n-1$, the polynomials $Xg_{r,n}(X)$ have
distinct degrees $n+1,n,\ldots,2$. Lemma~\ref{lem:morse}
therefore excludes only finitely many values of $t$ for which
the family $g_{r,n+1}$ fails the next induction condition.
Enlarge this finite set to include the values for which
\[
 \prod_{r=0}^{n-2}\bigl(g_{r,n}(X)+t\bigr)
\]
has a repeated root. This adds only finitely many values, by the
separability assertion in Lemma~\ref{lem:two-groups}.
Call the resulting finite set $F_n$.
We choose $a_n=t$ in $(0,\eta_n)\cap\Q$ outside $F_n$.

\smallskip
\noindent\emph{The symmetric choice.}
Use this choice when $n=2$ or $n\in B$. By
Lemma~\ref{lem:two-groups}(i), the monic polynomial
\[
 P_n(X,U)=\prod_{r=0}^{n-2}
             \frac{g_{r,n}(X)+1/U}{a_r}
\]
has regular splitting field with group
\[
 H_n=\prod_{r=0}^{n-2}\Sn_{n-r},
\]
in the indicated actions on its factors. Here the substitution
$T=1/U$ is an isomorphism of rational function fields.
Lemma~\ref{lem:hilbert} gives arbitrarily large positive integers
$u$ for which the specialized splitting field has group $H_n$
and is linearly disjoint from $E$. Take such a $u$ with
$1/u<\eta_n$ and $1/u\notin F_n$, and set
\[
 a_n=\frac1u.
\]
The finite set $F_n$ excludes only finitely many values of $u$.
The full product group means that the individual factor fields
are jointly linearly disjoint and have their respective full
symmetric groups. Reversal in \eqref{eq:all-identities}
preserves each splitting field, since $a_n\ne0$. Hence the
fields $K_{r,n}$ have the required groups, are jointly
linearly disjoint, and their compositum is linearly disjoint
from $E$.

\smallskip
\noindent\emph{The choice with one rational root.}
Use this choice when $n\geq3$ and $n\notin B$.
Apply Lemma~\ref{lem:two-groups}(ii) with $g_0=g_{0,n}$ and
the other polynomials $g_{r,n}$. After putting $R=-1/U$,
the product
\[
 \frac{Q_{g_{0,n}}(X,-1/U)}{a_0}
 \prod_{r=1}^{n-2}
 \frac{g_{r,n}(X)-g_{0,n}(-1/U)}{a_r}
\]
is monic and separable and has regular splitting field with
group
\[
 H_n'=\Sn_{n-1}\times\prod_{r=1}^{n-2}\Sn_{n-r}.
\]
By Lemma~\ref{lem:hilbert}, for arbitrarily large positive
integers $u$ the specialization has this full product group,
and its splitting field is linearly disjoint from $E$. Put
\begin{equation}\label{eq:root-choice}
 \alpha=-\frac1u,\qquad a_n=-g_{0,n}(\alpha).
\end{equation}
As $u\to\infty$,
\[
 -g_{0,n}(-1/u)=\frac{a_{n-1}}u+O(u^{-2})>0,
\]
so $0<a_n<\eta_n$ for all sufficiently large $u$.
The rational function $-g_{0,n}(-1/U)$ is nonconstant. Therefore the
condition $a_n\notin F_n$ removes only finitely many values of $u$.
Choose $u$ satisfying all these conditions.

We now have
\begin{equation}\label{eq:factorization}
 g_{0,n}(X)+a_n
       =(X-\alpha)Q_{g_{0,n}}(X,\alpha).
\end{equation}
The left side is separable. The other factor is irreducible of
degree $n-1$ and has group $\Sn_{n-1}$, because the specialized
group acts on its roots as the corresponding full symmetric
factor of $H_n'$. Since $n-1\geq2$, $\alpha$ is the unique rational root of
\eqref{eq:factorization}. Reversing the polynomial proves that
$f_n$ has unique rational root $-u$, that its remaining factor
is irreducible of degree $n-1$, and that
$G_n=1\oplus\Sn_{n-1}$. Each other factor gives
$\Gal(K_{r,n}/\Q)=\Sn_{n-r}$ for $r\geq1$. The product
group also gives joint disjointness of all fields $K_{r,n}$
at this stage, and their compositum is disjoint from $E$.

\smallskip
In both cases $a_n\notin F_n$ gives the required Morse and
critical-value conditions for every $g_{r,n+1}$, so the
induction continues. The bounds in \eqref{eq:bounds} hold by
\eqref{eq:stage-bound}. Lemma~\ref{lem:hutchinson} gives order
zero and all the stated assertions about zeros. In particular,
all $K_{r,s}$ are totally real. Induction on the last index
gives
\[
 \left[\prod_{\substack{2\leq s\leq n\\0\leq r\leq s-2}}
                 K_{r,s}:\Q\right]
   =\prod_{\substack{2\leq s\leq n\\0\leq r\leq s-2}}
                 [K_{r,s}:\Q].
\]
Every finite subfamily occurs for some $n$, proving joint
linear disjointness.
The computability assertion is proved in the following proposition.
\end{proof}

\subsection{Effective choices}

A rational sequence is computable if an algorithm returns its
$n$th term exactly from $n$. A real sequence $(\varepsilon_n)$
is uniformly computable if an algorithm, given $n,k$, returns a
rational $q_{n,k}$ with $|q_{n,k}-\varepsilon_n|\leq2^{-k}$.
A set is decidable if an algorithm decides membership at every input.
With these conventions, the choices above can be made uniformly
from the prescribed data.

\begin{proposition}\label{prop:computable}
If membership in $B$ is decidable and the positive real bounds
$\varepsilon_n$ are uniformly computable, the construction in
Theorem~\ref{thm:main} can be performed by a terminating exact search
at each degree. The resulting entire function can be approximated
effectively and uniformly on every closed disk with a given positive
rational radius.
\end{proposition}

\begin{proof}
First replace each $\varepsilon_n$ by a computable positive
rational number smaller than it. To do this, compute rational
approximations $q_{n,k}$ with
$|q_{n,k}-\varepsilon_n|\leq2^{-k}$ until
$q_{n,k}>2^{-k}$, and use $(q_{n,k}-2^{-k})/2$.
Positivity guarantees termination. Thus we may assume that all the
bounds are rational.

At a symmetric step, test $u=1,2,\ldots$ in order with $t=1/u$.
At a step with one rational root, use the same enumeration with
$t=-g_{0,n}(-1/u)$. The inequalities $0<t<\eta_n$ are decidable
in rational arithmetic. Separability of the current product and
the next simultaneous Morse condition are decidable by
discriminants and the resultant product in Lemma~\ref{lem:morse}.
Let $L$ be the common splitting field of the new factors.
Its compositum with $E$ can be constructed exactly: factor the
new polynomials over the current number field, adjoin a root of
an irreducible factor of degree greater than one, and repeat
until every factor is linear. Each adjunction adds a new root,
so the process terminates. Exact factorization and arithmetic
in number fields are effective; see
\cite[\S\S3.6.2 and~4.2]{Cohen}. The degrees in the resulting
tower compute $[EL:E]$. The remaining test is
\[
 [EL:E]=
 \begin{cases}
  \displaystyle\prod_{d=2}^n d!,&n=2\text{ or }n\in B,\\[2mm]
  \displaystyle(n-1)!\prod_{d=2}^{n-1}d!,&n\geq3,\ n\notin B.
 \end{cases}
\]
The right side is the largest possible degree, since the
group embeds in the corresponding product of symmetric
groups. Equality therefore gives the full product group and
linear disjointness from $E$.

Choose the first $u$ passing all tests. Lemma~\ref{lem:hilbert}
and the preceding proof guarantee that this search terminates.
This determines each coefficient exactly and uniformly from a
program deciding $B$ and a program computing the bounds. Only
finitely many membership queries are used for each coefficient.
No bound for the running time of the search is asserted.
For integers $R,N\geq1$, the error on $|z|\leq R$ after degree
$N$ is at most
\[
 \sum_{n>N}2^{-n^2}R^n.
\]
Once $R2^{-(2N+3)}\leq1/2$, the successive terms of this tail
decrease by a factor at most $1/2$, so the tail is at most
$2\cdot2^{-(N+1)^2}R^{N+1}$. This is an effective uniform error
bound on every prescribed disk.
\end{proof}

The same exact procedure determines the label of any rational
polynomial of degree $n\geq3$. First test separability; a
nonseparable polynomial is other by convention. For a separable
polynomial, compute the degree of its splitting field over $\Q$.
Degree $n!$ gives label $S$, degree $n!/2$ gives label $A$, and
all other degrees give label $O$: the only subgroup of index two
in $\Sn_n$ is $\An_n$. Thus the finite label tests used below
require only exact algebraic computations.

Two further choices can be incorporated into the induction.

\begin{remark}\label{rem:extra-field}
The same proof permits a fixed finite extension $E_0/\Q$ to be
included in $E$ at every step. For every finite set $I$ of
pairs $(r,s)$ with $0\leq r\leq s-2$, it then gives
\[
 \left[E_0\prod_{(r,s)\in I}K_{r,s}:E_0\right]
       =\prod_{(r,s)\in I}[K_{r,s}:\Q].
\]
Likewise, the negative integer root at a prescribed reducible
degree may be required to have absolute value larger than any
given bound, since the allowed integers $u$ are arbitrarily large.
\end{remark}

\subsection{Bounded positive coefficients}\label{sec:bounded}

We now restrict the coefficients to a fixed finite alphabet.
The topology and the uniform product measure give different
typical behaviour for the other frequency.

\begin{proposition}\label{thm:bounded-oscillation}
Fix an integer $L\geq35$, and put
$\Omega_L=\{1,\ldots,L\}^{\N_{\geq1}}$, with its product topology.
For $a\in\Omega_L$, let
\[
 f_a(x)=1+\sum_{j\geq1}a_jx^j.
\]
Every finite prefix has a computable continuation such that
\[
 \liminf_{N\to\infty}o_{f_a}(N)=0,
 \qquad \limsup_{N\to\infty}o_{f_a}(N)=1.
\]
The set of all such sequences is a dense $G_\delta$ in $\Omega_L$.
For the uniform product probability measure, however,
$O(f_a)=0$ almost surely. All these conclusions hold for the same
sequences over every fixed number field. Every $f_a$ has radius of
convergence exactly one.
\end{proposition}

A cylinder is the set of sequences beginning with a prescribed
finite word. It is both open and closed, and these cylinders
form a basis of the product topology on $\Omega_L$.

\begin{proof}[Proof of Proposition~\ref{thm:bounded-oscillation}]
Let $I_n(a)$ be the indicator that $f_{a,n}$ is other. Reversal makes $f_{a,n}$
monic with independent uniform coefficients in $\{1,\ldots,L\}$.
Theorems~1(a) and~6 of \cite{BarySorokerEtAl} give constants
$c,K>0$, depending only on $L$, such that
\begin{equation}\label{eq:bounded-random-bound}
 \mathbb E I_n\leq Kn^{-c}\qquad(n\geq3).
\end{equation}
Here the constant term is always nonzero, and the finitely many
degrees below the threshold in those theorems are absorbed into $K$.
Fix a prefix $w=(a_1,\ldots,a_m)$. Its cylinder has probability
$L^{-m}$, so
\[
 \mathbb E(o_{f_a}(N)\mid w)
 \leq L^m\mathbb E o_{f_a}(N)\longrightarrow0.
\]
Thus, for every $\varepsilon>0$, there are arbitrarily long finite
extensions with $o_{f_a}(N)<\varepsilon$.

There are also arbitrarily long extensions with
$o_{f_a}(N)>1-\varepsilon$. Choose a squarefree integer $k$ with
at least two prime factors and $\varphi(k)/k<\varepsilon/3$.
Such integers exist by Euler's product over the primes. Append
ones until the number of coefficients, including $a_0=1$, is
divisible by $k$. Let $S_r$ be the sum of the assigned coefficients
at indices congruent to $r\pmod k$, and put $M=\max_rS_r$.
Choose an integer $T\geq0$ with
$(L-1)T\geq\max_rS_r-\min_rS_r$. In $T$ further complete blocks
of length $k$, the increment $M+T-S_r$ can be assigned to residue
$r$: it lies in $[T,LT]$, and every integer in this interval is a
sum of $T$ members of $\{1,\ldots,L\}$. At the resulting endpoint
$m'$, all residue sums equal $C=M+T$, and hence
\[
 k\mid m'+1,\qquad
 f_{a,m'}(x)\equiv C(1+x+\cdots+x^{k-1})\pmod{x^k-1}.
\]
Continue by appending ones. If $n\geq m'$ and $\gcd(n+1,k)>1$, choose a
prime $q\mid\gcd(n+1,k)$. Evaluation at a primitive $q$th root
of unity shows that $\Phi_q$ divides $f_{a,n}$. This factor is
proper, since $q<k\leq m'+1$. These degrees are other, and their
periodic density is $1-\varphi(k)/k$. More explicitly, for $N>m'$,
\[
 o_{f_a}(N)\geq
 \frac{(N-m')(1-\varphi(k)/k)-k}{N}.
\]
This exceeds $1-\varepsilon$ for sufficiently large $N$.

Alternate the two extensions with rational $\varepsilon$ tending
to zero. The high extension is explicit. A low extension can be
found by enumerating finite words and using the exact label test
described after Proposition~\ref{prop:computable}; the existence
argument ensures termination.
This gives a computable continuation of every prefix. For integers
$h\geq2$ and $M\geq1$, both sets
\[
 \bigcup_{N\geq M}\{a:o_{f_a}(N)<1/h\},\qquad
 \bigcup_{N\geq M}\{a:o_{f_a}(N)>1-1/h\}
\]
are open and dense. Their intersection over $h,M$ is precisely
the asserted $G_\delta$, and it is dense by Baire's theorem.

On the other hand, \eqref{eq:bounded-random-bound} gives
$\mathbb E\sum_{n\geq3}I_n/n<\infty$, so this series is finite
almost surely. For $M<N$,
\[
 \frac1N\sum_{3\leq n\leq N}I_n
 \leq\frac MN+\sum_{n>M}\frac{I_n}{n},
\]
proving $O(f_a)=0$ almost surely. No independence of the nested
sections is used. Proposition~\ref{prop:containment-base} transfers
the other-frequency conclusions pointwise to every number field.
In particular, the same probability-one set works for all such fields.
Finally, $1\leq a_j\leq L$ gives radius one.
\end{proof}

For monic degree-$n$ polynomials whose nonleading coefficients
are independent and uniform on $\{1,\ldots,L\}$, with $L>e^{12}$,
Blachar, Breuillard, and Kozma \cite[Corollary~1.2]{BlacharEtAl}
prove symmetry with probability $1-O(1/\log n)$.

The estimate \eqref{eq:bounded-random-bound} also gives a computable continuation
with zero other frequency. We use conditional expectations to make
the choice effective from every prefix.

\begin{proposition}\label{prop:bounded-computable-zero}
For fixed $L\geq35$, every finite prefix in $\Omega_L$ has a
uniformly computable continuation with $O(f_a)=0$.
\end{proposition}

\begin{proof}
For the fixed alphabet size $L$, choose a positive rational $c$
and an integer $K$ satisfying \eqref{eq:bounded-random-bound}.
They are fixed parameters of the algorithm; the asserted
uniformity is in the prefix. We do not require an effective
choice of these constants from $L$. Put
\[
 W(a)=\sum_{n\geq3}\frac{I_n(a)}n,
 \qquad V(w)=\mathbb E(W\mid w).
\]
For a prefix $w$ of length $m$, the real number $V(w)$ is
computable uniformly in $w$. Each finite conditional expectation
is rational and can be computed by enumerating finite extensions
and their Galois groups. For $N\geq\max\{m,3\}$, the omitted tail is at most
\[
 L^mK\sum_{n>N}n^{-1-c}\leq L^mK N^{-c}/c.
\]
Also $V(w)=L^{-1}\sum_{b=1}^L V(wb)$. Approximate each child
value to error less than $2^{-m-3}$ and choose a child with least
approximate value. Its true value is at most
$V(w)+2^{-m-2}$. Along the resulting computable path, the values
$V(w)$ are therefore bounded. Each partial sum of $W$ is fixed
by a sufficiently long prefix and is at most $V(w)$, since the
remaining terms are nonnegative. Hence $W<\infty$, which implies $O(f_a)=0$
by the estimate in the preceding proof.
\end{proof}

A property is \emph{semidecidable under a promise} if an algorithm
halts exactly on the inputs having the property, among inputs
satisfying the promise. Here the inputs are programs for total
coefficient sequences.
The two uniform continuation procedures turn the halting problem
into a frequency-convergence problem within the fixed alphabet.

\begin{corollary}\label{cor:bounded-undecidable}
Under the promise that a program computes coefficients
$a_0=1$ and $a_j\in\{1,\ldots,L\}$, with fixed $L\geq35$,
neither existence of the other frequency nor its failure is
semidecidable. This holds over every fixed number field.
\end{corollary}

\begin{proof}
Both continuation procedures above are uniform in the prefix.
Given a machine, follow a fixed computable maximal-oscillation
sequence until it halts; after halting, retain the assigned prefix
and use Proposition~\ref{prop:bounded-computable-zero}. The other
frequency then exists exactly when the machine halts, so
nonconvergence is not semidecidable. Conversely, follow a fixed
computable zero-frequency sequence until the machine halts, and
then use the maximal-oscillation continuation of the assigned
prefix. The frequency exists exactly when the machine never
halts, so convergence is not semidecidable. At coefficient $n$,
simulating the machine for $n$ steps makes these reductions
uniform programs for total sequences. The ground-field assertion
again follows from Proposition~\ref{prop:containment-base}.
\end{proof}

\section{Local Galois criteria}\label{sec:arithmetic}
The arithmetic arguments use two ways to obtain large permutation
groups: a single short cycle, or several permutations with two cycles.
We first record the group criteria, then explain how local
factorizations and ramification determine the group over a number field.

\subsection{Permutation group criteria}

For $P\in\Q[x]$ of degree $n$, choose a nonzero rational multiple
$\widetilde P\in\Z[x]$. A prime $\ell$ is \emph{good for $\widetilde P$} if it divides
neither its leading coefficient nor its discriminant. If $P$ is
separable, multiplying it by a nonzero scalar changes its
discriminant by a $(2n-2)$th power, so its square class is unchanged.

A short cycle in a primitive group gives alternating containment.
The following form also covers cycles of composite length.

\begin{lemma}\label{lem:short-cycle}
Let $G\leq\Sn_n$ be primitive. If $G$ contains a single
$k$-cycle with $2\leq k\leq n/2$, then $G$ contains $\An_n$.
\end{lemma}
\begin{proof}
The classical Jordan--Marggraff transitivity theorem
\cite[Theorem~A]{LevingstonTaylor} makes $G$ at least
$(n-k+1)$-transitive, hence at least $(k+1)$-transitive.
After numbering the points, suppose
$\sigma=(1\,2\,\cdots\,k)$ belongs to $G$.
By transitivity on ordered $k$-tuples, a conjugate of $\sigma$
is $\tau=(1\,2\,\cdots\,k-1\,k+1)$.
Then $\sigma\tau^{-1}=(1\,k+1\,k)$ is a $3$-cycle.
Since $G$ is $3$-transitive, it contains every $3$-cycle,
and these generate $\An_n$.
\end{proof}

For the reciprocal families, local ramification gives two cycles
whose lengths need not be coprime. Varying these lengths rules out
block systems and the exceptional primitive groups.
The block obstruction and the use of M\"uller's classification below
follow the strategy of
\cite[Lemma~8.1, Corollary~8.2, and Section~9]{WeiJacobi}.

\begin{lemma}\label{two:lem:group}
Let $G\leq \Sn_n$ be transitive, with $n>64$. Suppose that a nonempty set
$\mathcal J$ of integers satisfies
\[
 n/2<j<n-\sqrt n\qquad(j\in\mathcal J),
\]
and that $G$ contains a permutation of cycle type $(j)(n-j)$
for every $j\in\mathcal J$. Suppose also that, for each
factorization $n=mr$ with $2\leq m\leq r$, some
$j\in\mathcal J$ is divisible by neither $m$ nor $r$.
Then $\An_n\subseteq G$.
\end{lemma}

\begin{proof}
If a permutation with exactly two point orbits preserves a block
partition with block size $m$ and $r$ blocks, its induced action
has either one or two block orbits. In the latter case each point
orbit is a union of whole blocks, so $m\mid j$. In the former
case each point orbit visits all $r$ blocks, so $r\mid j$.
Thus every such block partition would require $m\mid j$ or
$r\mid j$ for all $j\in\mathcal J$. Interchanging $m,r$ if
necessary, the hypothesis rules this out. Hence $G$ is primitive.

Suppose now that $G$ does not contain $\An_n$. Apply M\"uller's
classification \cite[Theorem~3.3]{Muller} to an element with
shorter cycle length $k=n-j$. The affine cases
have $k=1$, $k=4$, or $k=p$ with $n=p^e$, $e\geq2$, apart
from degrees at most $25$. These contradict $\sqrt n<k<n/2$.
The almost simple cases other than the natural alternating and
symmetric groups have $k=1$ or $k=n/2$, apart from degrees at
most $24$. These too are excluded. The product actions in
part~(2) of the classification have $n=r^2$, and both cycle
lengths are divisible by $r$.
Applying the classification to every element under consideration
would therefore give $r\mid j$ for every $j\in\mathcal J$.
The hypothesis applied to $n=r\cdot r$ excludes this last case.
Thus $G$ contains $\An_n$.
\end{proof}

We next express alternating containment by irreducibility and one
modular factorization. The witness prime and the prime factor degree
play different roles.

\begin{definition}\label{def:C}
For $P\in\Q[x]$ of degree $n\geq8$, put $C(P)=1$ if both conditions hold:
\begin{enumerate}
\item $P$ is irreducible over $\Q$;
\item for some good prime $\ell$, the reduction of $\widetilde P$ has an
irreducible factor of prime degree $p$ with $n/2<p\leq n-3$.
\end{enumerate}
Otherwise put $C(P)=0$. The other factors modulo $\ell$ may have
arbitrary degrees.
\end{definition}

This criterion is exact: allowing the witness prime to vary loses
no group containing $\An_n$.

\begin{proposition}\label{prop:recognition}
If $P\in\Q[x]$ is separable of degree $n\geq8$, then
\[
 C(P)=1\quad\Longleftrightarrow\quad\Gal(P/\Q)\supseteq\An_n.
\]
In particular, the definition is independent of the normalization.
\end{proposition}
\begin{proof}
A factor of degree $p$ supplies a Frobenius element with a $p$-cycle;
all its other cycles have total length $n-p<p$. A suitable power
kills them and retains a single $p$-cycle. Irreducibility gives
transitivity.

Suppose a nontrivial block system has block size $b$, where
$1<b\leq n/2$. If a block meeting the support of the $p$-cycle
contains a fixed point, it meets its translate and is invariant.
It would contain the whole support, contrary to $b<p$.
Thus the support is a union of blocks, and $b$ divides both $n$
and $p$, contradicting $p<n<2p$. The action is primitive.
Jordan's theorem gives $\An_n$, since the prime cycle fixes at
least three points \cite[Theorem~1.1]{Jones}.

Conversely, for $n>50$, Nagura's theorem supplies a prime
$n/2<p<3n/5\leq n-3$ \cite{Nagura}. For $8\leq n\leq50$,
one of $5,7,11,17,29$ satisfies $n/2<p\leq n-3$: the
intervals $[p+3,2p-1]$ cover $[8,57]$. Every such $p$ is odd. A group containing $\An_n$
contains a $p$-cycle. Chebotarev gives good primes with
factorization type $(p,1,\ldots,1)$; see
\cite{StevenhagenLenstra}. Containment also gives transitivity,
hence irreducibility.
\end{proof}

Rational irreducibility cannot be replaced by irreducibility modulo
some prime. When $n$ is even, $\An_n$ contains no $n$-cycle, so an
irreducible polynomial with group $\An_n$ is reducible modulo every
good prime. A fixed finite cutoff on the witness prime $\ell$ is
also not part of the criterion.

\subsection{Newton polygons and change of base field}
We use valuations with value group $\Z$ on the local ground field.
For a rational prime $p$ unramified in a number field $F$, the
valuation at any place above $p$ therefore satisfies $v(p)=1$.
The denominator of a Newton slope can supply the prime cycle used
in Proposition~\ref{prop:recognition} without a modular factorization.

\begin{lemma}\label{lem:newton}
Let $P\in F[X]$ be irreducible of degree $n$ over a number field $F$.
If a lower Newton polygon of $P$ has a slope whose reduced
denominator is a prime $p$ with $n/2<p\leq n-3$, then
$\Gal_F(P)\supseteq\An_n$.
\end{lemma}
\begin{proof}
A root valuation with denominator $p$ forces the ramification
index of its local field to be divisible by $p$. Thus $p$ divides
the order of the splitting-field group. Cauchy's theorem gives
an element of order $p$, necessarily a single $p$-cycle since
$2p>n$. Transitivity, the block argument in
Proposition~\ref{prop:recognition}, and Jordan's theorem give the
conclusion. This is the usual Newton-polygon criterion; compare
\cite[Theorem~2.2]{Hajir}.
\end{proof}

Two local factorizations can also prove global irreducibility if
their possible proper factor degrees are disjoint; compare
\cite[Proposition~2.1]{WeiJacobi}.

\begin{lemma}\label{lem:two-primes}
Let $P\in F[X]$ have degree $n$. Suppose that at two finite places
its lower Newton polygons have vertices
\[
 (0,0),\ (j_i,-1),\ (n,0)\qquad(i=1,2),
 \qquad n/2\leq j_1<j_2<n.
\]
Then $P$ is irreducible over $F$. A single lower Newton edge
from $(0,0)$ to $(n,-1)$ also implies irreducibility.
\end{lemma}
\begin{proof}
At the $i$th place, the two slopes have reduced denominators
$j_i$ and $n-j_i$. The Newton factorization theorem separates
the roots according to slope. Each factor on an edge has degree
divisible by its slope denominator, so each entire edge gives one
irreducible local factor. A proper factor over $F$ would therefore
have degree in both $\{j_1,n-j_1\}$ and $\{j_2,n-j_2\}$.
These sets are disjoint. The single-edge assertion follows in the
same way.
\end{proof}

Once the degree exceeds that of a fixed base field, alternating
containment is unchanged by extending scalars.

\begin{proposition}
\label{prop:containment-base}
Let $F/\Q$ be a number field and let $P\in\Q[X]$ be separable of degree
$n\geq5$ with $n>[F:\Q]$. Then
\[
 \Gal_F(P)\supseteq\An_n
 \quad\Longleftrightarrow\quad
 \Gal_\Q(P)\supseteq\An_n.
\]
Consequently, for every series with nonzero rational coefficients,
the other-degree labels over $F$ and over $\Q$ agree eventually.
In particular, $O_F(f)$ exists if and only if $O(f)$ exists, and
the two values are equal.
\end{proposition}
\begin{proof}
Let $L/\Q$ be the splitting field of $P$, put
$G=\Gal(L/\Q)$, and identify
$H=\Gal(LF/F)$ with $\Gal(L/(L\cap F))\leq G$.
Then $m=[G:H]=[L\cap F:\Q]\leq[F:\Q]<n$.
If $G$ contains $\An_n$, restrict the action on $G/H$ to
$\An_n$. Simplicity of $\An_n$ makes the kernel either trivial
or all of $\An_n$. The first alternative would embed $\An_n$
in $\Sn_m$, whereas $n!/2>m!$. Thus $\An_n$ fixes every
coset and lies in $H$. The reverse implication follows from
$H\leq G$. Containment of $\An_n$ is equivalent to being
symmetric or alternating. Repeated-root sections are other over
both fields, so the frequency assertion follows as well.
\end{proof}

For small degrees, an unramified prime provides another way to
control the change of base field. Odd inertia is particularly useful
because it cannot lie in a proper normal subgroup of $\Sn_n$.

\begin{lemma}\label{lem:odd-inertia-base}
Let $L/\Q$ be Galois, and let $F$ be unramified at a rational
prime $p$. Write $\widetilde F$ for its Galois closure and
$E=L\cap\widetilde F$.
\begin{enumerate}
\item If $\Gal(L/\Q)=\Sn_n$, $n\geq2$, and inertia at $p$
contains an odd permutation, then $E=\Q$.
\item If $n\geq5$, $\An_n\subseteq\Gal(L/\Q)\leq\Sn_n$,
and inertia at $p$ is nontrivial, then
$\An_n\subseteq\Gal(L/E)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Every conjugate of $F$ is unramified at $p$, and finite composita
of unramified extensions of $\Q_p$ are unramified. Thus
$\widetilde F$, and hence $E$, is unramified at $p$.
The normal subgroup $\Gal(L/E)$ therefore contains inertia
at $p$. Every proper normal subgroup of $\Sn_n$ lies in
$\An_n$; for $n=2,3,4$ this follows from the elementary lists.
This proves the first assertion. For $n\geq5$, every nontrivial
normal subgroup of $\An_n$ or $\Sn_n$ contains $\An_n$,
which proves the second.
\end{proof}

\section{Reciprocal coefficients and binomial sections}\label{sec:binomial}

The proof of Theorem~\ref{thm:reciprocal} has two parts. We choose
primes at which exactly one coefficient has valuation $-1$;
the resulting Newton polygon gives irreducible local factors of
complementary degrees. Varying these
degrees proves global irreducibility and alternating containment.
For even degrees, the same local calculation imposes quadratic
character conditions on the discriminant; the quadratic large sieve
then bounds the exceptional degrees uniformly in the multipliers.
Throughout this section, $s=a/b\in\Q\setminus\Z$ is in lowest
terms, with $b\geq2$. Let $C\geq0$ and let $F$ be a number
field. Write $\operatorname{rad}(b)$ for the product of the
primes dividing $b$, and set
\begin{align}
 M&=b\operatorname{rad}(b),\qquad Q=\operatorname{lcm}(M,6),
 \qquad H=\max\{3,|a|,b,C+1,R_F\},
 \label{eq:explicit-modulus}\\
 N(a,b,C,F)&=\left\lceil\max\left\{
       \exp(\max\{60,Q\}),100H\right\}\right\rceil.
 \label{eq:explicit-threshold}
\end{align}
All logarithms are natural. These bounds are chosen to make the
prime selection fully explicit; the half-integral cases admit
the sharper thresholds stated in the introduction.

\subsection{Primes avoiding two divisors}
Set
\[
 c=\begin{cases}
 2,&a,b\text{ odd},\\
 1,&\text{otherwise}.
 \end{cases}
\]
Then $(c,ab)=1$, $c<b$, and $b/c\geq3/2$.
Choose a reduced residue class $\rho\pmod Q$ as follows.
First impose
\begin{equation}\label{two:eq:class}
 c\rho\equiv a+b\pmod M.
\end{equation}
If $2\nmid M$, impose $\rho\equiv1\pmod2$. If $3\nmid M$,
choose $\rho\pmod3$ in $\{1,2\}$ so that
$c\rho-a\not\equiv0\pmod3$; at most one of these two residues
is excluded. These prescriptions are compatible by the Chinese
remainder theorem and give $(\rho,Q)=1$.
For any prime $p\equiv\rho\pmod Q$, the integer
\[
 j=\frac{cp-a}{b}
\]
is $1$ modulo $\operatorname{rad}(b)$ and is coprime to $6$.
Indeed $3\nmid j$ by construction. If $b$ is even, the class
\eqref{two:eq:class} makes $j$ odd. For odd $b$, either $a$ is even
and $c=1$, or $a$ is odd and $c=2$; in both cases $cp-a$ is odd.

The next estimate supplies the cycle lengths required by
Lemma~\ref{two:lem:group}. The surplus of primes will also allow
us to discard a bounded number of primes excluded by polynomial
weights.

\begin{lemma}\label{two:lem:primes}
Suppose $n\geq N(a,b,C,F)$, and put
\[
 \kappa=\frac{b}{8c},\qquad
 U=6\kappa n,\quad V=7\kappa n,\quad W=V-U=\kappa n,
 \qquad L=\log n.
\]
Let
\[
 \mathcal P=\{p\text{ prime}:U<p\leq V,\ p\equiv\rho\pmod Q\}.
\]
Then
\begin{equation}\label{two:eq:total}
 |\mathcal P|>\frac{4W}{5\varphi(Q)L}>\sqrt n.
\end{equation}
For every factorization $n=mr$, $2\leq m\leq r$, more than
\begin{equation}\label{two:eq:surplus}
 \frac{W}{10\varphi(Q)L}>\sqrt n
\end{equation}
primes in $\mathcal P$ satisfy
\[
 m\nmid\frac{cp-a}{b}\quad\text{and}\quad
 r\nmid\frac{cp-a}{b}.
\]
Every prime in $\mathcal P$ exceeds $n+C$ and $R_F$, and its
index satisfies
\[
 7n/10<j<9n/10,\qquad \sqrt n<n-j<n/2.
\]
\end{lemma}

The proof is given in Appendix~\ref{sec:explicit}, where all constants
are made explicit.

\subsection{The local discriminant}
One coefficient of valuation $-1$, between unit constant and leading
coefficients, determines the local factor degrees and, when both
degrees are odd, the local discriminant class. The remaining
coefficients need only be integral. For the local factorization
and tame-inertia argument, see also \cite[Lemma~6.1]{WeiJacobi}.
For $z\in\Q_p^\times$, write $[z]_p$ for its
class in $\Q_p^\times/\Q_p^{\times2}$.

\begin{lemma}\label{lem:two-edge-disc}
Let $p>n$ be an odd prime and let
$P(x)=\sum_{i=0}^n d_ix^i\in\Q_p[x]$. Suppose that
\[
 v_p(d_0)=v_p(d_n)=0,\qquad v_p(d_j)=-1
 \quad(0<j<n),
\]
and $v_p(d_i)\geq0$ for all other $i$. Put $k=n-j$.
Then $P$ has two irreducible factors over $\Q_p$, of degrees
$j,k$, and their root fields are totally and tamely ramified.
Moreover,
\begin{equation}\label{eq:two-edge-disc}
 v_p(\Disc P)=-n.
\end{equation}
If $j,k$ are odd, then
\begin{equation}\label{eq:two-edge-squareclass}
 [\Disc P]_p=[(-1)^{n/2-1}jk]_p.
\end{equation}
\end{lemma}

\begin{proof}
The Newton polygon has vertices $(0,0),(j,-1),(n,0)$.
The primitive slopes give one irreducible factor on each edge.
The $j$ roots on the first edge have valuation $1/j$; their
monic factor $A$ is Eisenstein, since its nonleading coefficients
lie in $p\Z_p$ and $v_p(A(0))=1$.
The other roots have valuation $-1/k$. If $B$ is their monic factor, then
$E(x)=x^kB(1/x)/B(0)$ is monic Eisenstein of degree $k$.
Both root fields are totally ramified and tame, since $j,k<p$.

For a monic Eisenstein polynomial $H$ of degree $e<p$, a root
$\alpha$ satisfies
\[
 H'(\alpha)=e\alpha^{e-1}(1+\eta),\qquad v_p(\eta)>0.
\]
Indeed, the leading derivative term has valuation $(e-1)/e$,
strictly less than every other term. For $K=\Q_p(\alpha)$,
the discriminant--norm identity therefore gives
\[
 \Disc H=(-1)^{e(e-1)/2}e^e
 N_{K/\Q_p}(\alpha)^{e-1}N_{K/\Q_p}(1+\eta).
\]
Thus $v_p(\Disc H)=e-1$. If $e$ is odd, this also gives
\begin{equation}\label{eq:odd-eisenstein-squareclass}
 [\Disc H]_p=[(-1)^{(e-1)/2}e]_p:
\end{equation}
the norm of $1+\eta$ is a principal unit and hence a square,
and the power of the norm of $\alpha$ is even.

Reversal gives
$\Disc B=\Disc E/E(0)^{2k-2}$, so
$v_p(\Disc B)=-(k-1)$. Every difference between a root of
$A$ and a root of $B$ has valuation $-1/k$, whence
$v_p(\Res(A,B))=-j$. The product formula for the discriminant,
and the fact that the leading coefficient of $P$ is a unit,
now give
\[
 v_p(\Disc P)=(j-1)-(k-1)-2j=-n.
\]
For square classes the leading-coefficient factor, the resultant
squared, and the reversal factor are all squares. Applying
\eqref{eq:odd-eisenstein-squareclass} to $A,E$ proves
\eqref{eq:two-edge-squareclass}.
\end{proof}

\subsection{Alternating containment}
Consider the polynomials $R_n$ in Theorem~\ref{thm:reciprocal}.
For $p\in\mathcal P$ of Lemma~\ref{two:lem:primes}, the unique
denominator divisible by $p$ is $a+bj=cp$. Its valuation is one,
and all multipliers are units. Lemma~\ref{lem:two-edge-disc}
therefore gives local factors of degrees $j,n-j$.
Since $p>R_F$, it is unramified in $F$. The normalized valuation
at any place above $p$ still satisfies $v(p)=1$, so the same
primitive Newton edges give two totally ramified local factors
over that completion.

Two distinct primes of $\mathcal P$ give distinct
$j_1,j_2>n/2$, so Lemma~\ref{lem:two-primes} proves
irreducibility over $F$.
Both local factors remain irreducible over every finite unramified
extension, since their primitive Newton slopes are unchanged.
Thus inertia acts transitively on each root set. The local splitting
group embeds in $\Sn_n$, so $p>n$ makes its order prime to $p$;
its inertia subgroup is therefore cyclic. One generator acts
simultaneously as a $j$-cycle and an $(n-j)$-cycle. This supplies
a permutation of cycle type $(j)(n-j)$ for every $p\in\mathcal P$.
Lemma~\ref{two:lem:primes}
verifies all the hypotheses of Lemma~\ref{two:lem:group},
which gives alternating containment. If $n$ is odd, this
two-cycle permutation has sign $(-1)^{n-2}=-1$, so the
group is $\Sn_n$.

\subsection{Counting the even exceptions}
For even $n$, the chosen progression makes both $j$ and $n-j$
odd. This already follows from the class modulo $M$: use
$j\equiv1\pmod{\operatorname{rad}(b)}$ for even $b$ and the
definition of $c$ for odd $b$. Put
\begin{equation}\label{eq:linear-disc-class}
 D_n=(-1)^{n/2}a(a+bn).
\end{equation}
Since $j\equiv-a/b$ and $n-j\equiv(a+bn)/b\pmod p$,
Lemma~\ref{lem:two-edge-disc} shows that
\begin{equation}\label{eq:local-quad-test}
 [\Disc R_n]_p=[D_n]_p.
\end{equation}
Here $p>|a|$ and $p\nmid b$. If $p\mid D_n$, the positive
integer $n-j<p$ would therefore be divisible by $p$, a contradiction.
The identity is local; no formula
for the rational square class of $\Disc R_n$ is being assumed.
Coprimality of $j,n$ is unnecessary in this step.

Let
\[
 W_F=(F^{\times2}\cap\Q^\times)/\Q^{\times2}.
\]
This is finite, since its nontrivial elements correspond to
quadratic subfields of $F$. Choose signed squarefree integer
representatives $\delta$. If $\Disc R_n$ is a square in $F$,
its rational square class is one such $\delta$, and
\eqref{eq:local-quad-test} implies
\begin{equation}\label{eq:twisted-quad-test}
 \left(\frac{\delta D_n}{p}\right)=1
\end{equation}
at every prime in the prescribed interval and progression, once
$n$ is sufficiently large in terms of $a,b,C,F$.
For this local test, the congruence modulo $M$ suffices:
the extra condition $3\nmid j$ was used only to select cycle lengths
for the containment argument.

Fix $Y$ and restrict even $n$ to $Y\leq n\leq9Y/8$. The value
of $c$ is fixed. The common prime set
\[
 \mathcal P_Y=\left\{p:
 \frac{27bY}{32c}<p<\frac{7bY}{8c},\quad
 p\equiv(a+b)c^{-1}\pmod M\right\}
\]
lies in the permitted interval for every such $n$, and has
$P_Y\asymp_{a,b}Y/\log Y$ elements by the prime number theorem
in arithmetic progressions \cite{Koukoulopoulos}. For fixed $\delta$, restrict
to $n$ whose discriminant has rational square class $\delta$,
and let $d_n$ be the signed squarefree part of $\delta D_n$.
If $d_n\ne1$, put
\[
 \Delta(d_n)=
 \begin{cases}
 d_n,&d_n\equiv1\pmod4,\\
 4d_n,&d_n\not\equiv1\pmod4.
 \end{cases}
\]
The primitive quadratic character
$\chi_{d_n}(m)=(\Delta(d_n)/m)$, with the Kronecker symbol,
has conductor $|\Delta(d_n)|\ll_{a,b,F}Y$.
This applies to positive and negative $d_n$ alike.
Equation~\eqref{eq:twisted-quad-test} says that
\[
 \sum_{p\in\mathcal P_Y}\chi_{d_n}(p)=P_Y.
\]

Heath--Brown's quadratic large sieve
\cite[Corollary~1]{HeathBrown} states that, for positive integers
$Q_0,Z$ and coefficients $z_m$ supported on squarefree integers,
\begin{equation}\label{eq:quadratic-sieve}
 \sum_{\substack{\chi\ \mathrm{real\ primitive}\\
                  \operatorname{cond}(\chi)\leq Q_0}}
 \left|\sum_{m\leq Z}z_m\chi(m)\right|^2
 \ll_\eta (Q_0Z)^\eta(Q_0+Z)\sum_{m\leq Z}|z_m|^2
 \qquad(\eta>0).
\end{equation}
Take $Q_0,Z\asymp_{a,b,F}Y$ large enough to include all the
conductors and all primes in $\mathcal P_Y$, and put
$z_m=\ind_{m\in\mathcal P_Y}$. Distinct nontrivial square classes
give distinct primitive characters, each contributing $P_Y^2$.
Thus the number of represented nontrivial square classes is
$O_{a,b,F,\eta}(Y^{2\eta}\log Y)$.
For each fixed signed squarefree $d$, the equation
\[
 \delta(-1)^{n/2}a(a+bn)=d t^2
\]
has $O_{a,b,F}(\sqrt Y)$ solutions in the interval: fix $n$
modulo four, then each positive integer $t\ll_{a,b,F}\sqrt Y$
determines at most one $n$. This also bounds the trivial class
$d=1$. Summing over the finite set $W_F$ gives
$O_{a,b,F,\eta}(Y^{1/2+2\eta}\log Y)$ exceptions.
Choose $\eta=\varepsilon/4$, absorb the logarithm into
$Y^{\varepsilon/2}$, and sum over intervals of ratio $9/8$.
Together with eventual alternating containment, this
proves Theorem~\ref{thm:reciprocal}.

\subsection{Series and polynomial weights}\label{sec:reciprocal-examples}
For a fixed sequence $(u_j)$, it suffices that every prime dividing
the numerator or denominator of $u_j$ be at most $j+C$.
This includes $u_j=v_j/(j!)^r$ for any bounded sequence of nonzero
integers $v_j$ and any fixed integer $r\geq0$. It also includes
$u_j=2^{-j^3}$; for $s>0$ this gives an entire function of order
zero with positive rational coefficients and symmetric frequency one.
Finite nonzero coefficient changes preserve the hypothesis after
enlarging $C$. A coefficient shift by $h$ replaces $s$ by $s+h$
and $u_j$ by $s u_{j+h}/(s+h)$, so the same conclusions hold
after every fixed shift.

For clarity, the classical specializations are
\begin{align*}
 H_s(x)&={}_2F_1(1,s;s+1;x)
       =\sum_{j\geq0}\frac{s}{s+j}x^j,\\
 {}_1F_r(s;s+1,\underbrace{1,\ldots,1}_{r-1};x)
       &=\sum_{j\geq0}\frac{s}{(s+j)(j!)^r}x^j
       \qquad(r\geq1).
\end{align*}
The second line includes Kummer's function at $r=1$.
At $s=1/2$, replacing $x$ by $-x$ where needed, these include
\[
 \frac{\operatorname{arctanh}\sqrt x}{\sqrt x},\qquad
 \frac{\arctan\sqrt x}{\sqrt x},\qquad
 \frac{\sqrt\pi\,\operatorname{erf}\sqrt x}{2\sqrt x}
   =\sum_{j\geq0}\frac{(-1)^j x^j}{j!(2j+1)}.
\]
The quotients have their removable singularities filled in at zero.
The identities use the standard hypergeometric and error-function
normalizations \cite[\S\S13.2,16.2,7.6]{DLMF}.
All these series have triple $(1,0,0)$ over every fixed number field.

The local proof allows polynomial weights whose prime divisors
need not satisfy the preceding bound.

\begin{corollary}\label{cor:polynomial-weights}
Let $r\geq0$ be an integer and let $P\in\Q[T]$ satisfy
$P(-s)\ne0$. Suppose $a_j\in\Q^\times$ and
\[
 a_j=\frac{P(j)}{(s+j)(j!)^r}
\]
for all sufficiently large $j$. Then, over every fixed number
field $F$, the sections of $\sum a_jx^j$ contain $\An_n$ for
all sufficiently large $n$, have group $\Sn_n$ for all sufficiently
large odd $n$, and have group $\Sn_n$ outside
$O_{s,P,r,F,\varepsilon}(X^{1/2+\varepsilon})$ degrees up to $X$.
The implied constant may also depend on the finitely many changed
coefficients. Appendix~\ref{sec:explicit-weights} gives an explicit
degree threshold in terms of these data. In particular, the frequency
triple is $(1,0,0)$.
\end{corollary}

\begin{proof}
Clear the fixed denominators of $P$. For sufficiently large
selected primes $p>n$, all ordinary coefficients are $p$-integral,
and the constant coefficient is a unit. At the special index
$j=(cp-a)/b$, we have
$P(j)\equiv P(-a/b)\not\equiv0\pmod p$, so the coefficient at
index $j$ has valuation $-1$.
Only primes dividing the numerator of $P(n)$ can spoil the unit
leading coefficient. Since $|P(n)|\ll_P n^{\deg P}$ and its
denominator is bounded, only $O_P(1)$ primes of size
comparable to $n$ are lost. The surplus in
Lemma~\ref{two:lem:primes} leaves two local factorizations for
irreducibility and a cycle length for each divisor-pair condition
in Lemma~\ref{two:lem:group}. Thus the same proof gives
irreducibility and alternating containment.
In the large-sieve step the character sum is at least
$P_Y-O_P(1)$; its square has the same order as $P_Y^2$.
The previous count applies without change.
\end{proof}

The nonzero-coefficient hypothesis permits the finitely many
zeros of $P(j)$ to be replaced by nonzero rationals. It cannot
be dropped: $P(T)=T$ gives a permanent factor $x$.
The condition $P(-s)\ne0$ is also necessary for this conclusion
in this generality: $P(T)=T+s$ and $r=1$ give $e^x$, with
positive alternating frequency.
For $r=0$, the corollary includes $cH_s(x)+R(x)$, where
$c\in\Q^\times$, $R\in\Q(x)$ has no finite pole except possibly
$1$, and all coefficients of the sum are nonzero. Indeed, the
eventual coefficients of $R$ are polynomial in the index, and
the resulting weight has value $cs\ne0$ at $-s$.

\subsection{Binomial sections and their exact eventual groups}
Define
\[
 T_n(y)=\sum_{j=0}^n(-1)^j\binom nj\frac{a}{a+bj}y^j,
 \qquad \gamma_n=\frac{(s+1)_n}{n!}.
\]
The affine identity
\begin{equation}\label{eq:binomialshift}
 B_{s,n}(1-y)=\gamma_nT_n(y)
\end{equation}
follows by comparing coefficients, since
\[
 \sum_{i=j}^n\frac{(s)_i}{i!}\binom ij
 =\frac{(s)_j}{j!}\frac{(s+j+1)_{n-j}}{(n-j)!}
 =\gamma_n\binom nj\frac{s}{s+j}.
\]
This is the normalized form of \cite[Equation~(2.2)]{WeiJacobi},
with Wei's parameter equal to $s-1$.
All scalar factors are nonzero. Every prime dividing $\binom nj$
is at most $n$, so Theorem~\ref{thm:reciprocal} applies to $T_n$.
It proves eventual alternating containment over $F$, with symmetry
in every sufficiently large odd degree.

The standard Jacobi formula \cite[Equation~18.5.7]{DLMF},
with hypergeometric parameters $-n,s;s+1$, is precisely
$\gamma_nT_n(1-x)$. It gives the identity
\begin{equation}\label{eq:jacobi-intro}
 B_{s,n}(x)=P_n^{(s,-n-1)}(2x-1),
\end{equation}
which expresses this family as Jacobi polynomials with one
parameter depending on the degree.

To distinguish the two possible groups, write $b_n=(s)_n/n!$.
The differential identity
\[
 (1-x)B_{s,n}'(x)-sB_{s,n}(x)=-(n+s)b_nx^n
\]
shows separability: a common zero of $B_{s,n},B_{s,n}'$ would
have to be zero. Evaluating at the roots and using
$B_{s,n}(1)=(n+s)b_n/s$ gives
\begin{equation}\label{eq:binomialdisc}
 \Disc(B_{s,n})=(-1)^{n(n-1)/2}s(n+s)^{n-1}b_n^{n-2}.
\end{equation}
For completeness, if $\theta_1,\ldots,\theta_n$ are the roots,
Vieta's formulas give $\prod_i\theta_i=(-1)^n/b_n$ and
$\prod_i(1-\theta_i)=B_{s,n}(1)/b_n$. Hence
\[
 \prod_i B_{s,n}'(\theta_i)
 =\frac{(n+s)^n b_n}{B_{s,n}(1)}=s(n+s)^{n-1}.
\]
Multiplication by $(-1)^{n(n-1)/2}b_n^{n-2}$ yields the formula.
The same formula and derivation appear in
\cite[Proposition~5.1]{WeiJacobi}. It also follows from the
parameter identity in \cite[Lemma~3]{FilasetaMoy}; see
\cite[Section~3]{CullinanHajirSell} for the underlying Jacobi
discriminant formula.

For even $n$, the rational square class in
\eqref{eq:binomialdisc} is $[D_n]$, with $D_n$ as in
\eqref{eq:linear-disc-class}. The already proved containment
therefore gives the classification in Theorem~\ref{thm:binomial}.
\textbf{The exact exceptional count.}
Over $\Q$, the parametrization used here is
\cite[Corollary~9.4]{WeiJacobi}; we also give the count over $F$.
Let $\mathcal W_F$ be the set of signed squarefree integer
representatives of $W_F$. For $r\in\{0,2\}$ put
$\sigma_r=(-1)^{r/2}$. Whenever $\delta\in\mathcal W_F$ satisfies
$\delta\sigma_ra>0$, let $d_{\delta,r}$ be the positive
squarefree part of $\delta\sigma_ra$, and set
\[
 h_{\delta,r}
 =\#\{v\bmod4b:d_{\delta,r}v^2\equiv a+br\pmod{4b}\}.
\]
Then the constant in Theorem~\ref{thm:binomial} is
\begin{equation}\label{eq:binomial-leading-constant}
 c_{s,F}=\frac1{4\sqrt b}
 \sum_{\substack{r\in\{0,2\},\ \delta\in\mathcal W_F\\
                   \delta\sigma_ra>0}}
 \frac{h_{\delta,r}}{\sqrt{d_{\delta,r}}}.
\end{equation}
In particular, it can be computed from the quadratic subfields
of $F$ and finitely many congruences.

To prove the formula, restrict to $n$ large enough that the group
classification holds and $a+bn>0$. On the class $n\equiv r\pmod4$,
an alternating group occurs exactly when $\delta D_n$ is a
rational square for some $\delta\in\mathcal W_F$. Its sign
requires $\delta\sigma_ra>0$. Writing
$\delta\sigma_ra=d_{\delta,r}t_0^2$, the square condition is
then equivalent to
\[
 a+bn=d_{\delta,r}v^2\qquad(v\in\Z_{>0}).
\]
Here $v$ is integral because $d_{\delta,r}$ is squarefree
and $a+bn$ is an integer. The congruence defining $h_{\delta,r}$ expresses exactly that
$n=(d_{\delta,r}v^2-a)/b$ is an integer in the required class
modulo four. Positive $v$ give distinct degrees. Counting them
in their residue classes gives
\[
 \frac{h_{\delta,r}}{4b}
 \sqrt{\frac{bX+a}{d_{\delta,r}}}+O_{s,F}(1)
 =\frac{h_{\delta,r}}{4\sqrt{b d_{\delta,r}}}\sqrt X
  +O_{s,F}(1).
\]
Different pairs $(\delta,r)$ give disjoint sets of degrees:
$r$ is fixed by $n$, and the rational discriminant class
uniquely determines $\delta$. Summing proves
\eqref{eq:binomialcount} and \eqref{eq:binomial-leading-constant}.
The omitted initial degrees contribute only a constant.
Every summand is nonnegative. Thus $c_{s,F}=0$ exactly when
all the congruences are insoluble, which is equivalent to
symmetry in every sufficiently large degree. If $a>0$, write
$a=dt^2$. The pair $(\delta,r)=(1,0)$ has the solution $v=t$,
so $c_{s,F}>0$ over every number field.

Over $\Q$, the congruences in \eqref{eq:binomial-leading-constant}
give the following closed formula.

\begin{corollary}\label{cor:binomial-alternating}
Write $|a|=dt^2$ with $d>0$ squarefree and $t\in\Z_{>0}$,
and let $\omega(b)$
count the distinct prime divisors of $b$. Write $v_2$ for the
$2$-adic valuation. Then
\begin{equation}\label{eq:binomial-rational-constant}
 c_{s,\Q}=\frac{2^{\omega(b)-1}}{\sqrt{bd}}
\end{equation}
if $a>0$. For $a<0$, the same formula holds precisely when $b$
is odd, every prime divisor of $b$ is $1$ modulo $4$, and
$v_2(|a|)$ is zero or odd; otherwise $c_{s,\Q}=0$.
Thus the exponent $1/2$ is sharp for every positive nonintegral
parameter. For $a<0$, the stated conditions are necessary and
sufficient for infinitely many alternating degrees.
\end{corollary}

\begin{proof}
Write $|a|=dt^2$, where $d>0$ is squarefree and $t\in\Z_{>0}$.
If $a>0$, only
$r=0$ contributes, and the congruence is
$d v^2\equiv a\pmod{4b}$. It has exactly
$2^{\omega(b)+1}$ solutions modulo $4b$.
For odd $b$, the congruence modulo $b$ is
$v^2\equiv t^2\pmod b$, with $2^{\omega(b)}$ solutions since
$(t,b)=1$. Modulo four it requires $v$ to have the same parity
as $t$, giving two further choices. If $b$ is even, then $d,t$
are odd and the congruence is $v^2\equiv t^2\pmod{4b}$.
The odd prime powers give two roots each, and the power of
$2$ in $4b$ gives four. Both cases yield
\eqref{eq:binomial-rational-constant}.

Suppose $a<0$ and put $A=|a|$. Now only $r=2$ contributes,
with congruence
\begin{equation}\label{eq:negative-binomial-congruence}
 d v^2\equiv2b-A\pmod{4b}.
\end{equation}
If $b$ is even, then $A$ is odd and, for $n\equiv2\pmod4$,
\[
 D_n=A(bn-A)\equiv2bA-1\equiv3\text{ or }7\pmod8.
\]
There is no square. For odd $b$, the congruence modulo $b$
is $v^2\equiv-t^2\pmod b$. Since $(t,b)=1$, it is soluble
exactly when every prime divisor of $b$ is $1$ modulo $4$;
when soluble it has $2^{\omega(b)}$ solutions. Modulo four,
\eqref{eq:negative-binomial-congruence} is soluble exactly
when $v_2(A)$ is zero or odd. Indeed, if $A$ is odd it requires
$v$ odd; if $v_2(A)=1$ it requires $v$ even; and if $v_2(A)>1$
it requires $d v^2\equiv2\pmod4$, which is possible exactly
when $d$ is even, equivalently when $v_2(A)$ is odd.
Each soluble case has two residues modulo four. The Chinese
remainder theorem therefore gives $2^{\omega(b)+1}$ solutions
in precisely the cases stated in Corollary~\ref{cor:binomial-alternating}.
This proves the asserted rational constant and the criterion
for infinitely many alternating degrees.
\end{proof}

For example,
$s=-1/2$ gives eventual symmetry in every degree, whereas
$s=-1/5$ has $X^{1/2}/\sqrt5+O(1)$ alternating degrees up to $X$.

\textbf{A numerical upper bound.}
Put $N_0=N(a,b,0,F)$, or
$N_0=N_2(a,0,F)$ when $b=2$, and set $D=|\Disc F|$ and
$d=[F:\Q]$. Then, for $X\geq1$,
\begin{equation}\label{eq:binomial-numerical-count}
\begin{split}
 \#\{1\leq n\leq X:\Gal_F(B_{s,n})\ne\Sn_n\}
 \leq N_0-1+2d\bigl(\lfloor\sqrt{D|a|(|a|+bX)}\rfloor+1\bigr).
\end{split}
\end{equation}
Indeed, $W_F$ has at most $d$ elements: their square roots
generate a multiquadratic subfield of $F$ of degree $|W_F|$.
The squarefree representatives satisfy $|\delta|\leq D$ by
the quadratic discriminant formula and the discriminant tower
formula. On each of the two even classes modulo four,
$\delta D_n$ is a nonconstant integral affine function with
absolute value at most $D|a|(|a|+bX)$. Each nonnegative square
value occurs at most once. Summing these counts and adding the
degrees below $N_0$ proves \eqref{eq:binomial-numerical-count}.

\subsection{Central-binomial and half-integral sections}
The same local witnesses prove the uniform half-integral criterion
and the central-binomial classification.
The assertion for $C_n$ in Proposition~\ref{prop:centralirred}
is Wei's Theorem~B(i) \cite{WeiJacobi}.
We include the irreducibility argument in a form that also applies
to the reciprocal sections and the rational multiplier rows below.

\begin{proposition}\label{prop:centralirred}
For every $n\geq1$, both $C_n$ and
$H_{1/2,n}(x)=\sum_{j=0}^nx^j/(2j+1)$ are irreducible over $\Q$.
\end{proposition}

\begin{proof}
By \eqref{eq:binomialshift}, it suffices in the first case to
consider $T_n(y)=\sum_{j=0}^n(-1)^j\binom{n}{j}y^j/(2j+1)$.
If $n\geq5$, Ramanujan's strengthening of Bertrand's postulate
gives two primes in $(n+1/2,2n+1]$:
$\pi(x)-\pi(x/2)\geq2$ for $x\geq11$
\cite[Section~2]{Ramanujan}. For either prime, the only coefficient
of valuation $-1$ is at $j=(p-1)/2\in[n/2,n]$; all others
are units. If $j=n$, the single primitive Newton edge proves
irreducibility. Otherwise a proper factor has degree $j$ or
$n-j$, and two distinct values of $j\in[n/2,n)$ give disjoint
possibilities. For $n=1$ the claim is immediate; for $n=2,3$,
use $p=5,7$, respectively. At $n=4$, the primes $5,7$ give
incompatible factor degrees $\{2\}$ and $\{1,3\}$.
The same witnesses work for $H_{1/2,n}$, since removing the
binomial multipliers leaves these valuations unchanged.
\end{proof}

The irreducibility proof is independent of the multipliers. To obtain
the uniform containment result, we combine the preceding prime
estimates with finite lists of local witnesses.

\begin{proposition}\label{thm:uniform-half}
Let
\[
 R_n(x)=\sum_{j=0}^n\frac{u_{n,j}}{2j+1}x^j,
 \qquad u_{n,j}\in\Q^\times,
\]
where every $u_{n,j}$ is a unit at every prime $p>n$.
Over a number field $F$, the polynomial $R_n$ is irreducible
for every $n\geq R_F$. Its Galois group contains $\An_n$
whenever $n\geq R_F$ and $n\ne6$.
In every odd degree $n\geq R_F$, its group is $\Sn_n$.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{thm:uniform-half}]
The proof of Proposition~\ref{prop:centralirred} uses only the
valuations at primes $p>n$, so it applies to every admissible row.
If $n\geq R_F$, these primes are unramified in $F$, and the
primitive Newton edges remain unchanged over its completions.
This proves irreducibility over $F$. At $n<p<2n$, tame inertia
has cycle type $(j)(n-j)$, where $j=(p-1)/2$.

For $n\geq\max\{10^6,R_F\}$, alternating containment follows
from \eqref{eq:half-threshold}. For $65\leq n<10^6$,
Table~\ref{tab:central-packets} gives three primes $p_i=2j_i+1$
whose indices are pairwise coprime and satisfy
\[
 n/2<j_i<n-\sqrt n.
\]
For every factorization $n=mr$ with $m,r>1$, each of $m,r$
divides at most one $j_i$. Some index is therefore divisible by
neither, so Lemma~\ref{two:lem:group} gives alternating
containment. To verify a row with degree range $[u,v]$, let
$j_-,j_+$ be its smallest and largest indices and check
\[
 u>64,\quad u>j_+,\quad (u-j_+)^2>u,\quad v<2j_-.
\]
These inequalities persist throughout the interval. The ranges
cover every degree from $65$ to $1530621$. The accompanying
verifier checks the endpoints, all primalities by trial division,
and the three gcds in each row.

\begin{table}[tbp]
\centering\small
\begin{tabular}{r@{--}r l}
\toprule
\multicolumn{2}{c}{Range of $n$}&Primes $p_1,p_2,p_3$\\
\midrule
65&101&$103,107,113$\\
101&165&$167,179,181$\\
166&261&$263,293,307$\\
262&477&$479,487,491$\\
477&885&$887,907,911$\\
879&1665&$1667,1697,1699$\\
1666&3201&$3203,3229,3251$\\
3200&6267&$6269,6271,6287$\\
6253&12327&$12329,12343,12347$\\
12322&24405&$24407,24419,24421$\\
24405&48485&$48487,48491,48497$\\
48484&96485&$96487,96497,96527$\\
96484&192339&$192341,192343,192347$\\
192334&383757&$383759,383777,383791$\\
383758&766229&$766231,766247,766277$\\
766230&1530621&$1530623,1530647,1530709$\\
\bottomrule
\end{tabular}
\caption{Three-prime certificates for central-binomial and half-integral
reciprocal sections. The indices $(p_i-1)/2$ are pairwise coprime.}
\label{tab:central-packets}
\end{table}

For $5\leq n\leq64$, outside $\{6,10,12,24\}$,
Table~\ref{tab:central-small-primes} supplies a prime
$n+1<p\leq2n-3$ with $\gcd(n,(p-1)/2)=1$.
The interval rows have prime $j=(p-1)/2$ and
$j+2\leq n\leq2j-1$; the remaining gcds are
$\gcd(11,9)=\gcd(22,15)=\gcd(23,21)=1$.
Powers of inertia isolate both cycles of lengths $j,n-j$.
The longer cycle forces primitivity. Indeed, a block meeting
its support and a fixed point is invariant and would contain
all $j>n/2$ support points. Otherwise the support is a union
of blocks, so the block size divides both $j$ and $n$, contrary
to coprimality. The shorter cycle has $2\leq n-j<n/2$;
Lemma~\ref{lem:short-cycle} gives alternating containment.

\begin{table}[tbp]
\centering\small
\begin{tabular}{crr}
\toprule
Degrees $n$&Prime $p$&$j=(p-1)/2$\\
\midrule
$5$&$7$&$3$\\
$7$--$9$&$11$&$5$\\
$11$&$19$&$9$\\
$13$--$21$&$23$&$11$\\
$22$&$31$&$15$\\
$23$&$43$&$21$\\
$25$--$45$&$47$&$23$\\
$43$--$64$&$83$&$41$\\
\bottomrule
\end{tabular}
\caption{Single-prime certificates in the remaining degrees below $65$.}
\label{tab:central-small-primes}
\end{table}

For $n=10,12,24$, the prime $2n-1$ supplies an $(n-1)$-cycle,
which makes the transitive action doubly transitive and hence
primitive. In degree ten, M\"uller's classification
\cite[Theorem~3.2]{Muller} leaves only $\An_{10}$ and $\Sn_{10}$:
$10$ is neither a prime power nor $p+1$ for a prime $p$,
and is neither $12$ nor $24$. In degrees $12,24$, the
additional primes $19,41$ give cycle types $(9)(3),(20)(4)$.
Neither occurs in a primitive group not containing $\An_n$:
the shorter lengths in the other degree-$12$ cases are
$1,2,4,6$, and those in degree $24$ are $1,3,12$
\cite[Theorem~3.3]{Muller}.

Degrees two and three follow from irreducibility. In degree
four, inertia at $7$ gives a $3$-cycle; a transitive subgroup
of $\Sn_4$ containing such a cycle contains $\An_4$.
For odd $n\geq3$, a Bertrand prime $n<p<2n$ gives an odd
two-cycle inertia permutation, so the group is $\Sn_n$.
Degree one is immediate.
\end{proof}

In particular, $\max\{7,R_F\}$ is a uniform threshold for
alternating containment. If $v_j$ are nonzero integers with
$|v_j|\leq B$ and $r\in\Z_{\geq0}$, the sections of
\[
 \sum_{j\geq0}\frac{v_j}{(2j+1)(j!)^r}x^j
\]
are irreducible and contain $\An_n$ for every
$n\geq\max\{7,B,R_F\}$, with group $\Sn_n$ in odd degree.
Indeed, every prime dividing $v_j$ or $j!$ is then at most $n$.

We can now determine every central-binomial group. Only degree six
requires a local witness beyond the uniform criterion.

\begin{proof}[Proof of Theorem~\ref{thm:central}]
We have $C_n(x)=B_{1/2,n}(4x)$. By \eqref{eq:binomialshift}, an
affine change of variable and a nonzero scalar multiplication give
\[
 T_n(y)=\sum_{j=0}^n\frac{(-1)^j\binom nj}{2j+1}y^j.
\]
Every binomial multiplier is a
unit at primes $p>n$. Proposition~\ref{thm:uniform-half} therefore
gives alternating containment over $F$ for $n\geq R_F$,
$n\ne6$, and the full symmetric group in odd degree.

For degree six, the prime $11$ gives a $5$-cycle, so
irreducibility implies primitivity. We have
\[
 C_6(x)\equiv
 4(x-1)(x^2+3)(x^3+4x^2+x+2)\pmod5.
\]
The quadratic and cubic factors have no roots in $\F_5$.
Thus the reduction is squarefree with factor degrees $(1,2,3)$,
and the cube of Frobenius is a transposition. Hence the group over
$\Q$ is $\Sn_6$. For $T_6$, the single
primitive Newton edge at $13$ gives an odd $6$-cycle.
Lemma~\ref{lem:odd-inertia-base}(1) preserves $\Sn_6$ over
every $F$ with $R_F\leq6$.

In even degree, \eqref{eq:binomialdisc} gives discriminant
square class $[(-1)^{n/2}(2n+1)]$. Alternating containment
and the discriminant criterion prove \eqref{eq:central-field}.
Over $\Q$ this class is a square precisely when
$2n+1=(2r+1)^2$, equivalently $n=2r(r+1)$ with $r\geq1$;
such $n$ is automatically divisible by four. This proves
\eqref{eq:central-all}.

The deduction of the reduction criterion from the group
classification is the argument in \cite[Remark~9.6]{WeiJacobi};
here it applies in every degree.
A monic polynomial irreducible modulo a prime is squarefree
there. Dedekind's theorem therefore forces an $n$-cycle in
its Galois group. When $n=2r(r+1)$, the group $\An_n$
contains no $n$-cycle, so $x^nC_n(1/x)$ has no irreducible
reduction. In all other degrees the group is $\Sn_n$, and
Chebotarev gives relative prime density $(n-1)!/n!=1/n$ for
irreducible reductions \cite{StevenhagenLenstra}. This proves
Sun's assertion \cite[part~(ii)]{SunCatalan}.
\end{proof}

The exact number of alternating degrees is
\begin{equation}\label{eq:central-count}
 \#\{3\leq n\leq X:\Gal_\Q(C_n)=\An_n\}
 =\left\lfloor\frac{\sqrt{2X+1}-1}{2}\right\rfloor
 =\sqrt{X/2}+O(1)\qquad(X\geq1).
\end{equation}
The irreducibility of $C_n$, proved by Wei
\cite[Theorem~B(i)]{WeiJacobi} and recalled in
Proposition~\ref{prop:centralirred}, is the central-binomial case
of Sun's factorial-ratio assertion \cite{SunOEIS}; the broader
assertion remains a separate question.

The excluded degree in the uniform criterion admits only one further
group-theoretic possibility.

\begin{remark}
In degree six, the same row hypothesis and $R_F\leq6$ restrict
$\Gal_F(R_6)$ to $\Sn_6$ or $\operatorname{PGL}_2(5)$ in its action
on six points. Indeed, inertia at $11$ gives a $5$-cycle and
hence primitivity; inertia at $13$ gives an odd $6$-cycle.
M\"uller's \cite[Theorem~3.2]{Muller} leaves precisely these
two possibilities. This does not assert that the smaller
group occurs for an admissible row.
\end{remark}

For the unweighted reciprocal sections, a second finite-field
calculation resolves degree six. The real roots also determine the
group in degrees congruent to two modulo four.

\begin{corollary}\label{cor:half-reciprocal-all}
Put $H_n(x)=\sum_{j=0}^n x^j/(2j+1)$.
For every number field $F$ and every $n\geq R_F$,
$\Gal_F(H_n)$ contains $\An_n$ and is $\Sn_n$ when $n$ is odd.
Over $\Q$, its group is $\Sn_n$ whenever $4\nmid n$.
\end{corollary}
\begin{proof}
Only degree six remains. Inertia at $11$ gives a $5$-cycle,
so the group over $\Q$ is primitive. The monic polynomial $13H_6$
satisfies
\[
 13H_6(x)\equiv
 (x+4)(x^2+12x+8)(x^3+13x^2+2)\pmod{17}.
\]
The quadratic and cubic factors have no roots in $\F_{17}$.
The reduction is therefore squarefree with factor degrees $(1,2,3)$,
and the cube of Frobenius is a transposition, giving $\Sn_6$.
The single primitive Newton edge at $13$ supplies an odd
$6$-cycle, so Lemma~\ref{lem:odd-inertia-base} transfers the
group to every $F$ with $R_F\leq6$.

For even $n$, the identity
\[
 H_n(x)=\int_0^1\sum_{j=0}^n(xt^2)^j\,dt>0
 \qquad(x\in\R)
\]
follows from the finite geometric sum: for $x<0$ the integrand is
$(1-(xt^2)^{n+1})/(1-xt^2)>0$, and for $x\geq0$ its constant
term is one and all other terms are nonnegative.
Thus there are no real roots, and
complex conjugation has sign $(-1)^{n/2}$. This proves
symmetry when $n\equiv2\pmod4$; odd degrees were already
settled by Proposition~\ref{thm:uniform-half}.
\end{proof}

For comparison, a fixed integral exponent $s\geq2$ is outside
Theorem~\ref{thm:reciprocal}. Formula~\eqref{eq:binomialdisc}
still gives $A((1-x)^{-s})=0$: the square classes on $n\bmod4$
are the positive nonsquare polynomials $s(n+s)$ and
$s\prod_{j=1}^{s-1}(n+j)/(s-1)!$ on classes zero and one,
and negative values on the other two classes, so
Proposition~\ref{prop:squareclass} applies. Also
\[
 B_{s,n}(x)=\frac1{(s-1)!}
 \frac{d^{s-1}}{dx^{s-1}}\sum_{j=0}^{n+s-1}x^j,
\]
and \cite[Theorem~2]{BorisovEtAl} gives irreducibility in density
one. Alternating containment in density one is an additional
question. The case $s=1$ is geometric, with triple $(0,0,1)$;
nonpositive integral $s$ gives eventually zero coefficients.

\section{Catalan sections}\label{sec:catalan}
Let $c_j=\binom{2j}{j}/(j+1)$ for $j\geq0$, and write
\[
 P_n(x)=\sum_{j=0}^n c_jx^j,\qquad Q_n(x)=x^nP_n(1/x).
\]
Seki proved that $P_n$ is irreducible over $\Q$ for every
$n\geq1$ \cite[Theorem~1.1]{Seki}. To prove
Theorem~\ref{thm:catalan}, we first show that its Galois group is
primitive. Local inertia rules out all block systems with at least
three blocks. A possible system of two blocks requires a different
argument: congruences for the two root sums force their product
to have a value incompatible with transitivity. The reduction
identities and trace congruences come from Seki's irreducibility
argument \cite[Section~4]{Seki}; the step here is to apply them
to blocks of the Galois action. Once primitivity is established,
the same local cycles give the symmetric group and the stated
bound over a number field.

\subsection{Local cycles and discriminants}
The polynomial $Q_n$ is monic integral, has coefficient $1$ at
$x^{n-1}$, and all its complex roots satisfy
\begin{equation}\label{eq:catalanroots}
 |\alpha|\leq\max_{1\leq j\leq n}\frac{c_j}{c_{j-1}}
 =4-\frac6{n+1}<4
\end{equation}
by the Enestr\"om--Kakeya bound.
Fix a prime $n+1<p\leq2n$, and put
\[
 k=\frac{p-1}{2},\qquad d=n-k.
\]
Then $1\leq d<n/2$. Since $p>n+1$, the factorial formula for
$c_j$ gives $v_p(c_j)=0$ for $j\leq k$ and $v_p(c_j)=1$
for $k<j\leq n$. The lower Newton polygon of $Q_n$
therefore consists of the edge from $(0,1)$ to $(d,0)$,
followed by a horizontal edge. Modulo $p$ we have
\begin{equation}\label{eq:catalanreduction}
 \overline{Q_n}=x^d\overline{Q_k},\qquad
 2\overline{Q_k}(x)=x^{k+1}-(x-4)^{k+1}.
\end{equation}
The second identity follows by comparing coefficients, using
$2c_j\equiv-(-4)^{j+1}\binom{k+1}{j+1}\pmod p$.
Consequently
\[
 \overline{Q_k}(x)\bigl(x^{k+1}+(x-4)^{k+1}\bigr)
       =2(x^p+x-4).
\]
The polynomial on the right has derivative $2$.
Thus $\overline{Q_k}$ is squarefree, and its roots satisfy
\begin{equation}\label{eq:catalan-frobenius}
 \gamma^p=4-\gamma.
\end{equation}
These identities also appear in \cite[Section~4.1]{Seki}.

Hensel's lemma gives $Q_n=A_pB_p$ over $\Z_p$, with
$A_p,B_p$ monic, $\overline{A_p}=x^d$, and
$\overline{B_p}=\overline{Q_k}$. Since $B_p(0)$ is a unit
and $v_p(Q_n(0))=1$, the constant coefficient of $A_p$ has
valuation one. Thus
$A_p$ is Eisenstein. A root generates a totally ramified
extension of degree $d<p$, and its splitting field is tame.
The squarefree reduction of $B_p$ makes its splitting field
unramified. Inertia is therefore cyclic, transitive on the
$d$ roots of positive valuation, and trivial on the other roots.
A generator acts as a $d$-cycle on this set and fixes all
remaining roots.

We also record the discriminant valuation. Each root $\alpha$
of $A_p$ has valuation $1/d$. In $A_p'(\alpha)$ the leading
term $d\alpha^{d-1}$ has valuation $(d-1)/d$, strictly less
than that of every other term. Hence
$v_p(\Disc(A_p))=d-1$. The discriminant of $B_p$ and the
resultant of $A_p,B_p$ are units. Reversal preserves the
discriminant, and therefore
\begin{equation}\label{eq:catalan-disc-local}
 v_p(\Disc(P_n))=v_p(\Disc(Q_n))=d-1.
\end{equation}

\subsection{Explicit primes in a short interval}
Write $I_n=(n+1,4n/3]$, and let $\pi(I_n)$ denote the number
of primes in this interval. We need primes in specified residue
classes, as well as a lower bound that prevents all primes in
$I_n$ from lying in one progression of large modulus.

\begin{lemma}\label{lem:catalan-primes}
For $n\geq1000$, the interval $I_n$ contains a prime in
each reduced residue class modulo $4$ and modulo $6$.
For $n\geq16384$ it also satisfies
\begin{equation}\label{eq:catalan-primecount}
 \pi(I_n)>\frac{2n}{7\log n}.
\end{equation}
\end{lemma}
\begin{proof}
Put $u=4n/3$ and $\ell=n+1$, and write
$\theta(x;q,a)=\sum_{p\leq x,\ p\equiv a\,\mathrm{mod}\,q}\log p$
and $\theta(x)=\theta(x;1,1)$.
Ramar\'e--Rumely \cite[Theorems~1 and~2, p.~398]{RamareRumely}
give, for $q=1,4,6$ and $(a,q)=1$,
\[
 \max_{1\leq t\leq x}
 \left|\theta(t;q,a)-\frac{t}{\varphi(q)}\right|
 \leq
 \begin{cases}
  2.072\sqrt{x},&1\leq x\leq10^{10},\\
  \varepsilon_q x/\varphi(q),&x\geq10^{10},
 \end{cases}
\]
where $\varepsilon_1=0.000213$ and
$\varepsilon_4=\varepsilon_6=0.004560$.
Applying the maximum bound with the common endpoint $x=u$
handles the transition at $10^{10}$ as well.

Since $4.144\sqrt{4/3}<24/5<5$, for $q=4,6$ the difference
$\theta(u;q,a)-\theta(\ell;q,a)$ is at least
\[
 \begin{cases}
  n/6-1/2-5\sqrt n,&u\leq10^{10},\\
  (1/6-0.006080)n-1/2,&u\geq10^{10}.
 \end{cases}
\]
Both are positive for $n\geq1000$. For the first, its value
at $1000$ exceeds $37/6$, since $\sqrt{1000}<32$, and it
increases thereafter. This proves the residue-class assertion.

For $q=1$ and $n\geq16384=2^{14}$, the same bounds give
\[
 \frac{\theta(u)-\theta(\ell)}{n}
 >\frac13-\frac1{16384}-\frac3{80}.
\]
Indeed, in the lower range the error is less than
$24/(5\sqrt n)\leq3/80$; in the upper range it is
$0.000568<3/80$. Since $\log n>9$ and
$\log(4/3)<3/10$, we have $\log n/\log u>30/31$.
It follows that
\[
 \pi(I_n)\frac{\log n}{n}
 \geq\frac{\theta(u)-\theta(\ell)}n\frac{\log n}{\log u}
 >\frac{30}{31}\left(\frac13-\frac1{16384}-\frac3{80}\right)
 =\frac{72689}{253952}>\frac27.
\]
\end{proof}

For the finite range we use the prime sets in
Table~\ref{tab:catalan-packets}. Each row has the following
properties: all listed primes belong to $I_n$ throughout
the indicated range; their numbers $(p-1)/2$ have gcd one;
and both odd residue classes modulo four occur.
The overlapping ranges cover every integer
$33\leq n\leq17325$. The accompanying verifier checks these
assertions by integer arithmetic, using trial division for
primality.

\begin{table}[tbp]
\centering\small
\begin{tabular}{r l@{\qquad}r l}
\toprule
Range of $n$&Primes&Range of $n$&Primes\\
\midrule
$33$--$39$&$41,43$&$598$--$785$&$787,797$\\
$40$--$45$&$47,53$&$775$--$1029$&$1031,1033$\\
$46$--$57$&$59,61$&$1030$--$1365$&$1367,1373$\\
$55$--$69$&$71,73$&$1359$--$1787$&$1789,1811$\\
$67$--$81$&$83,89$&$1788$--$2379$&$2381,2383$\\
$82$--$105$&$107,109$&$2377$--$3165$&$3167,3169$\\
$105$--$135$&$137,139$&$3165$--$4215$&$4217,4219$\\
$136$--$177$&$179,181$&$4194$--$5571$&$5573,5591$\\
$172$--$225$&$227,229$&$5514$--$7347$&$7349,7351$\\
$220$--$281$&$283,293$&$7344$--$9779$&$9781,9787,9791$\\
$280$--$357$&$359,373$&$9757$--$13005$&$13007,13009$\\
$348$--$459$&$461,463$&$13000$--$17325$&$17327,17333$\\
$451$--$597$&$599,601$&&\\
\bottomrule
\end{tabular}
\caption{Prime sets with $\gcd\{(p-1)/2\}=1$ and both
residue classes modulo four.}\label{tab:catalan-packets}
\end{table}

\subsection{Excluding smaller blocks}
Suppose a permutation group preserves blocks of size $m$
and contains a single $d$-cycle with $d>m$. A block meeting
both its support and a fixed point would be invariant under
the cycle and contain the entire support, a contradiction.
Thus the support is a union of whole blocks, and $m\mid d$.

By Seki's theorem the group $G_n=\Gal(Q_n/\Q)$ is transitive.
Suppose $n\geq33$ and it preserves blocks of size
$2\leq m\leq n/3$. Then $m\mid n$. Every prime $p\in I_n$
supplies a cycle of length $d=n-(p-1)/2>n/3\geq m$, so
\begin{equation}\label{eq:catalanprogression}
 p\equiv1\pmod{2m}\qquad(p\in I_n).
\end{equation}
For $33\leq n<16384$, this contradicts the gcd condition
in Table~\ref{tab:catalan-packets}.

Now let $n\geq16384$. Lemma~\ref{lem:catalan-primes}
excludes $m=2,3$ by the residue classes $3\bmod4$ and
$5\bmod6$. For $m\geq4$ we have $\varphi(2m)\geq4$.
Set $y=(n-3)/3$ and $M=y/(2n^{3/5})$.
If $m\leq M$, the Brun--Titchmarsh inequality for short intervals
\cite[Theorem~2, (1.10)]{MontgomeryVaughanSieve} gives
\[
 \pi(I_n)
 <\frac{2y}{\varphi(2m)\log(y/(2m))}
 \leq\frac{5y}{6\log n}
 <\frac{5n}{18\log n}<\frac{2n}{7\log n},
\]
contrary to \eqref{eq:catalan-primecount}.
Here $y/(2m)\geq n^{3/5}>1$, as required by that inequality.
If $m>M$, the progression in \eqref{eq:catalanprogression}
contains at most $y/(2m)+1<n^{3/5}+1$ integers in $I_n$.
For $n\geq16384$,
\[
 (n^{-2/5}+n^{-1})\log n<\frac27,
\]
since the left side decreases on this range, and at the left
endpoint it is less than
$10(1/40+1/16384)=2053/8192<2/7$.
We used $\log16384<10$ and $16384^{2/5}>40$.
This again contradicts \eqref{eq:catalan-primecount}.
The only proper divisor of $n$ larger than $n/3$ is $n/2$;
it remains to exclude a system of two blocks.

\subsection{Excluding two blocks by their traces}
Suppose now that $n\geq33$ and there are two blocks of size
$n/2$. Let $A,B$ be their root sums. The group permutes
the blocks, so
\[
 A+B=-1,\qquad T=AB\in\Z,\qquad |T|<4n^2.
\]
The integrality follows because $T$ is a Galois-invariant
algebraic integer; the bound follows from
\eqref{eq:catalanroots}.

Let $L$ be the splitting field, fix a prime $n+1<p\leq2n$,
and choose a prime $\mathfrak p$ of $L$ above $p$. Let $R$ be
the set of $d$ roots with positive $\mathfrak p$-adic valuation.
If $d>1$, the inertia cycle has fixed roots and hence cannot
interchange the two blocks. Its orbit $R$ is therefore contained
in one block; the same conclusion is immediate for $d=1$.
The decomposition group preserves the nonempty set $R$, so it
fixes the block containing $R$ and consequently both blocks.

An arithmetic Frobenius lift thus permutes the unit roots in
each block. If a block has $h$ such roots and $S$ is the sum
of their reductions modulo $\mathfrak p$, this permutation
gives $S^p=S$, while \eqref{eq:catalan-frobenius} gives
$S^p=4h-S$. Thus $S=2h$. The two blocks have $n/2$ and
$n/2-d$ unit roots, and all other roots reduce to zero.
Consequently $A,B$ reduce to $n$ and $n-2d$, in some order.
Since $T\in\Z$ and $\mathfrak p\cap\Z=p\Z$, we obtain
\[
 T\equiv n(n-2d)=n(p-1-n)\equiv-n(n+1)\pmod p.
\]

For $n\geq24$, three applications of Nagura's theorem
\cite[Theorem, p.~180]{Nagura} give distinct primes
\[
 n+1<p_1<p_2<p_3<(6/5)^3(n+1)<2n.
\]
Consequently
\[
 \prod_{n+1<p\leq2n}p>(n+1)^3>5n^2+n.
\]
This product divides the integer $T+n(n+1)$, whose absolute
value is less than $5n^2+n$. Therefore $T=-n(n+1)$, and
$A,B$ are the two distinct rational roots $n,-n-1$ of
$Z^2+Z-n(n+1)$. Transitivity requires an element
interchanging the two blocks and hence their sums, which
is impossible for distinct rational numbers. Thus $G_n$
is primitive for every $n\geq33$.

\subsection{The symmetric group in every degree}
For every $n\geq33$, Table~\ref{tab:catalan-packets} and
Lemma~\ref{lem:catalan-primes} supply a prime $p\in I_n$
with $p\equiv2n+1\pmod4$. The associated cycle has even
length $d=(2n+1-p)/2$, with $2\leq d<n/2$.
Lemma~\ref{lem:short-cycle} yields $\An_n\subseteq G_n$.
An even-length cycle is an odd permutation, so $G_n=\Sn_n$.

For $3\leq n\leq32$, Table~\ref{tab:catalan-small} gives
two squarefree reductions of $Q_n$. The factor degrees modulo
$p$ are $(1,n-1)$. The partition $\lambda_q$ modulo $q$
contains exactly one quadratic factor, with all other factors
of odd degree. Dedekind's theorem
\cite[Theorem~8.23]{Milne} therefore supplies an
$(n-1)$-cycle and an element with an odd power equal to a
transposition. A transitive group containing an $(n-1)$-cycle
is primitive: the block containing its fixed point must
either be a singleton or contain the entire support.
A primitive group containing a transposition is symmetric.
Indeed, the graph whose edges are its conjugate transpositions
has components forming a block system; it is connected,
and its edge transpositions generate $\Sn_n$.
Degrees one and two follow directly from irreducibility.

\begin{table}[tbp]
\centering\small
\begin{tabular}{rrrl@{\qquad}rrrl}
\toprule
$n$&$p$&$q$&$\lambda_q$&$n$&$p$&$q$&$\lambda_q$\\
\midrule
3&5&5&$(1,2)$&18&53&7&$(1^2,2,3,11)$\\
4&2&7&$(1^2,2)$&19&59&13&$(1,2,3,13)$\\
5&3&53&$(2,3)$&20&191&13&$(1^2,2,3,13)$\\
6&5&19&$(1,2,3)$&21&73&7&$(1,2,9^2)$\\
7&23&53&$(2,5)$&22&139&59&$(1,2,5,7^2)$\\
8&47&29&$(1^3,2,3)$&23&83&97&$(1^2,2,5,7^2)$\\
9&41&23&$(1^2,2,5)$&24&73&79&$(2,7,15)$\\
10&61&7&$(1,2,7)$&25&127&83&$(1^2,2,21)$\\
11&37&7&$(1^2,2,7)$&26&13&59&$(1^3,2,21)$\\
12&103&37&$(2,5^2)$&27&421&5&$(1,2,3,21)$\\
13&53&37&$(1^4,2,7)$&28&281&5&$(1^2,2,3,21)$\\
14&53&37&$(1,2,11)$&29&97&13&$(1^2,2,25)$\\
15&47&107&$(1,2,3,9)$&30&379&179&$(2,9,19)$\\
16&211&127&$(1,2,13)$&31&113&149&$(2,29)$\\
17&53&7&$(1,2,3,11)$&32&311&97&$(1,2,29)$\\
\bottomrule
\end{tabular}
\caption{Squarefree factorizations of $Q_n$ modulo two primes.
The factor degrees modulo $p$ are $(1,n-1)$; exponents in
$\lambda_q$ count distinct irreducible factors of the indicated degree.}\label{tab:catalan-small}
\end{table}

For a squarefree polynomial $f\in\F_p[x]$, successive gcds
with $x^{p^j}-x$, removing the factors already found,
determine the number of irreducible factors of degree $j$.
The accompanying verifier implements this procedure with
integer arithmetic and checks squarefreeness separately.

\subsection{An explicit bound over a number field}
We claim that for every $n\geq2$ there is a prime $p>n$ with
odd inertia in the splitting field of $P_n$. For $n\geq33$
we already have a prime $n+1<p<2n$ with
$p\equiv2n+1\pmod4$; its inertia cycle has even length.
For $7\leq n\leq32$, primes with these properties are:
\[
\begin{array}{c|l@{\qquad}c|l}
p& n\text{ odd}&p&n\text{ even}\\\hline
11&7,9&13&8,10\\
19&11,13,15,17&17&12,14\\
23&19,21&29&16,18,20,22,24,26\\
31&23,25,27,29&37&28,30,32\\
43&31&&
\end{array}
\]
At $n=5$, take $p=7$, which gives a $2$-cycle. The remaining
degrees have the following exact discriminants and odd-valuation
prime divisors:
\[
\begin{array}{c|r|r}
n&\Disc(P_n)&p\\\hline
2&-7&7\\
3&-543&181\\
4&533489&4409\\
6&-1318026434480736&181
\end{array}
\]
In each row $p>n$ and $v_p(\Disc(P_n))=1$. The quadratic
extension defined by the discriminant is consequently ramified
at $p$, so the sign character is nontrivial on inertia.
These small discriminants are also checked by the accompanying
integer-arithmetic verifier.

For $n\geq\max\{2,R_F\}$, the chosen prime $p>n$ is unramified
in $F$, so Lemma~\ref{lem:odd-inertia-base}(1) gives
$\Gal_F(P_n)=\Sn_n$. The degree-one case is immediate. Hence
\begin{equation}\label{eq:catalan-field-threshold}
 \Gal_F(P_n)=\Sn_n\qquad(n\geq R_F).
\end{equation}
This completes the proof of Theorem~\ref{thm:catalan}.

\section{Arithmetic families}\label{sec:rational}
We begin with a family of rational functions whose coefficients
are eventually constant. Their sections are quotients of trinomials, and their
Galois groups can be determined by the classical inertia and
transposition argument; compare \cite[Section~4.4, Remark~2]{Serre}.
The following consequence of Minkowski's bound will control
ramification at $2$.

\begin{lemma}\label{lem:tame2}
A number field unramified at every odd prime and tamely ramified
at $2$ is $\Q$.
\end{lemma}
\begin{proof}
Suppose the field has degree $d\geq2$, discriminant $D$, and
$r_2$ conjugate pairs of nonreal embeddings. The tame discriminant formula
gives $|D|\leq2^{d-1}$, whereas Minkowski's bound
\cite[Theorem~4.3]{Milne} gives
\[
 |D|\geq(\pi/4)^{2r_2}(d^d/d!)^2
 \geq(\pi/4)^d(d^d/d!)^2\geq\pi^d/4>2^{d-1}.
\]
The inequality $d^d/d!\geq2^{d-1}$ follows by induction, since
the successive ratio is $(1+1/d)^d\geq2$. The last inequality
holds at $d=2$ and becomes stronger thereafter.
\end{proof}

For the family below, parity detects the reducible sections.
In the remaining degrees, the preceding lemma allows us to
recover the whole group from inertia at odd primes.

\begin{proposition}\label{thm:powers2}
Let $k=2^a$, where $a$ is a positive integer, and put $h_k=(1+x^k)/(1-x)$.
For every $n\geq k$,
\[
 \Gal((h_k)_n/\Q)=\Sn_n\quad\text{if }n\text{ is even},
 \qquad (h_k)_n(-1)=0\quad\text{if }n\text{ is odd}.
\]
Consequently $(S(h_k),A(h_k),O(h_k))=(1/2,0,1/2)$.
\end{proposition}
\begin{proof}
Put $N=n+1$ and $m=N-k$. Reversal gives
\begin{equation}\label{eq:Q}
 x^n(h_k)_n(1/x)=Q(x):=\frac{x^N+x^m-2}{x-1}.
\end{equation}
If $n$ is odd, $N,m$ are even and $Q(-1)=0$.
Suppose $n$ is even. Then $N,m$ are odd and $\gcd(N,m)=1$.

The polynomial $R=x^N+x^m-2$ has no root of modulus less than
one. On the unit circle, equality in the triangle inequality
forces $x^N=x^m=1$, hence $x=1$. This root is simple, since
$R'(1)=N+m>0$.
All roots of the monic integral polynomial $Q$ therefore have
modulus greater than one. Since $Q(0)=2$, a nontrivial monic
integral factorization would give two constant coefficients of
absolute value at least two, with product two. Gauss's lemma
gives a contradiction. Thus $Q$ is irreducible.

Fix an odd prime $p$, and let $\alpha\in\overline{\F_p}$ be
a multiple root of the reduction of $R$. Then $\alpha\ne0$ and
\[
 \alpha^N+\alpha^m=2,\qquad N\alpha^N+m\alpha^m=0.
\]
No such root exists if $p\mid Nm(N-m)$. Otherwise
\[
 \alpha^N=-2m/(N-m),\qquad \alpha^m=2N/(N-m).
\]
Coprimality of $N,m$ makes it unique if it exists, and
$\alpha^2R''(\alpha)=-2Nm\ne0$. Thus the only possible repeated
root is double. The same holds after division by $x-1$.
Inertia can only permute roots with the same reduction. Thus
each inertia group at an odd prime is trivial or generated by
a single transposition on the roots of $Q$.

At $2$,
\[
 Q(x)\equiv x^m(x+1)^{k-1}\pmod2.
\]
Hensel factorization gives $Q=AB$ in $\Z_2[x]$, with $A,B$
monic of degrees $m,k-1$ and reductions $x^m,(x+1)^{k-1}$.
Since $Q(0)=2$ and $B(0)$ is odd, $A$ is Eisenstein.
Its odd degree makes its root field tame.
For $k=2$, $B$ is linear. For $k\geq4$,
$v_2(Q(1))=v_2(2N-k)=1$, and $A(1)$ is odd.
Thus $B(x+1)$ is Eisenstein of odd degree.
Tame local extensions remain tame under conjugacy and compositum
\cite[Theorem~2.1]{ConradTame}. Hence the splitting field $L$
of $Q$ is tame at $2$.

Let $H$ be the normal subgroup of $\Gal(L/\Q)$ generated by all
inertia groups at odd primes. Its fixed field is unramified
outside $2$ and tame at $2$, so Lemma~\ref{lem:tame2} makes it
$\Q$. The whole group is generated by transpositions.
Irreducibility makes it transitive, so it is $\Sn_{N-1}$.
Reversal preserves the splitting field and its root action.
\end{proof}

The case $k=2$, which is the example in \eqref{eq:h2}, also
shows that the coefficient tail does not determine the frequencies.

\begin{corollary}\label{cor:tail}
Neither the frequency triple nor the zero--one property is
invariant under changes to finitely many coefficients.
\end{corollary}
\begin{proof}
The series $2/(1-x)$ has cyclotomic splitting fields and triple
$(0,0,1)$, whereas $2/(1-x)-h_2=1+x$.
\end{proof}

\begin{remark}\label{rem:katz-multipliers}
Nicholas Katz suggested considering the more general family
\[
 h_{N,k}(x)=\frac{1+Nx^k}{1-x},\qquad N\in\Z_{\geq1},\quad k\in\Z_{\geq2}.
\]
For $n\geq k$, reversal gives
\[
 x^n(h_{N,k})_n(1/x)
 =\frac{x^{n+1}+Nx^{n+1-k}-(N+1)}{x-1}.
\]
If $d=\gcd(n+1,k)$, the cyclotomic part of $(h_{N,k})_n$ is
exactly $(x^d-1)/(x-1)$. Indeed, equality in the triangle
inequality shows that a unit-circle root $\zeta$ of the numerator
satisfies $\zeta^{n+1}=\zeta^{n+1-k}=1$, and conversely.
These roots are simple, since the derivative at such a root is
$(n+1+N(n+1-k))\zeta^{-1}\ne0$.
Thus, when $k=2^a$ with $a\geq1$, every odd section of degree
at least $k$ has the factor $x+1$, whereas every even section
of degree at least $k$ has no cyclotomic factor.

We leave as a question here whether
\[
 (S(h_{N,k}),A(h_{N,k}),O(h_{N,k}))=(1/2,0,1/2)
 \qquad(N\geq1,\ k=2^a,\ a\geq1).
\]
The stronger assertion that every even section of degree at
least $k$ has symmetric group fails for arbitrary $N$:
\[
 (h_{11,4})_4(x)=1+x+x^2+x^3+12x^4
 =(1+3x+4x^2)(1-2x+3x^2).
\]
This finite exception does not decide the general frequency question.
Proposition~\ref{prop:katz-three-four} below settles the case $N=3,k=4$,
and Remark~\ref{rem:katz-small-prime-tails} settles the cases
$N=2,4,8,16$ with $k=2^a$.
\end{remark}

\begin{remark}\label{rem:katz-prime-constant}
Katz observed in correspondence that the root-location argument also applies when
$N+1$ is prime. For $n\geq k$, put $A=n+1$, $m=A-k$,
$M=N+1$, and $d=\gcd(A,k)$. The preceding argument shows that
\begin{equation}\label{eq:katz-noncyclotomic}
 C_{N,k,n}(X)=\frac{X^A+NX^m-M}{X^d-1}
\end{equation}
is monic integral, has constant coefficient $M$, and has all
its roots strictly outside the unit circle. If $M=p$ is prime,
every nonconstant monic integral factor has constant coefficient
of absolute value greater than one, so two such factors cannot
have product $p$. Thus $C_{p-1,k,n}$ is irreducible and
\[
 (h_{p-1,k})_n\text{ is irreducible over }\Q
 \quad\Longleftrightarrow\quad \gcd(n+1,k)=1.
\]
The irreducible degrees have density $\varphi(k)/k$.
This is also a special case of
\cite[Theorem~3]{KoleyReddyPrime}.

The same argument and a Newton polygon cover some composite
constants. For $p\mid M$, exactly $m$ roots of $C_{N,k,n}$
have positive $p$-adic valuation, all equal to $v_p(M)/m$.
Indeed,
\[
 C_{N,k,n}(X)=X^m\sum_{i=0}^{k/d-1}X^{di}
       +M\sum_{i=0}^{m/d-1}X^{di}.
\]
If a monic integral factor $U$ contains $t$ of these roots, then
$v_p(U(0))=t\,v_p(M)/m$ is an integer. Thus, if $p\mid U(0)$,
$U$ contains at least $m/\gcd(m,v_p(M))$ of them.
Consequently, $C_{N,k,n}$ is irreducible if $M=p^e$ and
$\gcd(m,e)=1$. It is also irreducible if
$\gcd(m,v_p(M))=1$ for every $p\mid M$ and $m>k-d$:
every nonconstant factor would have degree at least $m$, while
$\deg C_{N,k,n}<2m$.
In particular, $(h_{11,4})_n$ is irreducible for every even
$n\geq6$. For $n\geq8$, use $M=12$ and $m=n-3$ odd.
At $n=6$, reducibility would force two cubic factors, whereas
$(X^7+11X^3-12)/(X-1)$ has no real root.

For every fixed $N,k$ and all sufficiently large $n$,
$(h_{N,k})_n$ is irreducible if and only if $\gcd(n+1,k)=1$.
This follows from Schinzel's large-gap theorem
\cite[Theorem~1.2]{SawinShustermanStoll}, applied to the
polynomials $1+NX^k$ and $-M$. The simple poles of
$MX^k/(X^k+N)$ exclude the exceptional power cases, and
\eqref{eq:katz-noncyclotomic} is the nonreciprocal part of the
trinomial. The preceding local proofs also control the indicated
small degrees.
\end{remark}

\begin{remark}\label{rem:katz-primitivity}
Katz also suggested using primitivity and a transposition.
A primitive subgroup $G\leq\Sn_n$ containing a transposition is
$\Sn_n$: the graph of its conjugate transpositions has a
$G$-invariant partition into connected components, so it is
connected and its edge transpositions generate $\Sn_n$.

Suppose a subgroup of a transitive group has one orbit
of size $n-c>n/2$ and fixes the other $c>0$ roots. A proper
block containing a fixed root cannot meet the long orbit:
it would be invariant under this subgroup and contain the whole orbit.
Hence every block size divides both $n$ and $c$, proving
primitivity when $\gcd(n,c)=1$.
For $n\geq k$, put $m=n+1-k$. If $N=p-1$ with $p$ prime,
$p\nmid k$, and $\gcd(n+1,k)=1$, reduction gives
\[
 X^n(h_{p-1,k})_n(1/X)
 \equiv X^m\frac{X^k-1}{X-1}\pmod p.
\]
The second factor is squarefree. Hensel lifting gives one
Eisenstein factor of degree $m$, while the other roots are
unramified. Thus, if $n>2(k-1)$, every possible block size divides
\begin{equation}\label{eq:katz-block-divisibility}
 \gcd(n,k-1).
\end{equation}
This uses an inertia orbit, so it remains valid when $p\mid m$.

In Proposition~\ref{thm:powers2}, a generator of tame inertia
at $2$ instead acts with two cycles of lengths $m$ and $k-1$.
These also give primitivity when $\gcd(n,k-1)=1$. Indeed,
on a proper block system the induced action has one or two
orbits. In the first case the number of blocks divides both
cycle lengths; in the second the block size divides both.
This condition does not cover every degree, and a transposition
must still be exhibited. The ramification argument above treats all degrees uniformly.
\end{remark}

\begin{proposition}\label{prop:katz-three-four}
For $h_{3,4}=(1+3x^4)/(1-x)$, every even section of degree
$n\geq2$ has group $\Sn_n$, and every odd section of degree
$n\geq3$ is reducible. Hence
\[
 (S(h_{3,4}),A(h_{3,4}),O(h_{3,4}))=(1/2,0,1/2).
\]
Moreover, $(h_{11,4})_n$ has group $\Sn_n$ for every even
$n\geq8$ with $3\nmid n$.
\end{proposition}
\begin{proof}
Take $N\in\{3,11\}$ and an even degree $n\geq4$ in the stated
range. Put $N+1=4u$ and $m=n-3$, and let
$Q=(X^{m+4}+NX^m-(N+1))/(X-1)$.
Remark~\ref{rem:katz-prime-constant} proves irreducibility in
the degrees under consideration. At $2$, Hensel factorization
gives $Q=UV$, with $U\equiv X^m$ and $V\equiv(X+1)^3\pmod2$.
The Newton edge of slope $-2/m$ makes the root field of $U$
totally ramified of odd degree $m$, hence tame.
Writing $Q(1+Z)=\sum c_jZ^j$, expansion gives
$c_0=4(um+1)$ and $c_1\equiv c_2\equiv2\pmod4$.
Since $U(1+Z)$ has odd constant and linear coefficients,
\[
 V(1+Z)=Z^3+bZ^2+cZ+d,\qquad
 4\mid b,\quad v_2(c)=1,\quad 8\mid d.
\]
Its Newton polygon gives
$V(1+Z)=(Z-\delta)(Z^2+aZ+b_0)$ with
$v_2(\delta),v_2(a)\geq2$ and $v_2(b_0)=1$.
The quadratic is Eisenstein, and its root field has
discriminant valuation $3$.
Wild inertia therefore gives a transposition, and squaring a
lift of a tame inertia generator gives a single $m$-cycle.
The root field $K$ of $Q$ also satisfies
\begin{equation}\label{eq:katz-local-two-disc}
 v_2(\Disc K)=m-1+3=n-1.
\end{equation}
If $n\geq8$ and $3\nmid n$, apply the block argument of
Remark~\ref{rem:katz-primitivity} to the cyclic subgroup generated
by the $m$-cycle. This gives primitivity and hence $\Sn_n$,
proving the assertion for $N=11$.

For $N=3$, the remaining even degrees $n\geq4$ satisfy
$3\nmid n+1$, so the numerator is squarefree modulo $3$.
At every other odd prime, the repeated-root calculation in
Proposition~\ref{thm:powers2} again gives trivial inertia or
a transposition. Let $H$ be the normal subgroup generated by
odd-prime inertia. If $H$ is not transitive, the setwise
stabilizer of an $H$-orbit containing a root defines a
nontrivial field $E\subseteq K$ unramified outside $2$.
For $b=[K:E]$, the discriminant tower gives
\[
 b\,v_2(\Disc E)\leq n-1=b[E:\Q]-1.
\]
Thus $|\Disc E|\leq2^{[E:\Q]-1}$, contradicting the Minkowski
estimate in the proof of Lemma~\ref{lem:tame2}.
Hence $H$ is transitive and generated by transpositions, so
$H=\Sn_n$. Degree two is immediate, and the odd sections
of $h_{3,4}$ have the factor $x+1$.
\end{proof}

\begin{remark}\label{rem:katz-small-prime-tails}
The same local methods, combined with Odlyzko's discriminant
bound, give further exact frequencies. Let
\[
 (N,p,e)\in\{(2,3,1),(4,5,1),(8,3,2),(16,17,1)\},
 \qquad N+1=p^e.
\]
For every fixed even $k\geq2$ with $p\nmid k$, all sufficiently
large degrees satisfying $\gcd(n+1,k)=1$ have symmetric group.
Consequently,
\begin{equation}\label{eq:katz-small-prime-frequencies}
 (S(h_{N,k}),A(h_{N,k}),O(h_{N,k}))
 =\left(\frac{\varphi(k)}k,0,1-\frac{\varphi(k)}k\right).
\end{equation}
For $k=2^a$, the triple is $(1/2,0,1/2)$ for each of these
four multipliers.

Indeed, take $n\geq3k$ with $\gcd(n+1,k)=1$, and put
$A=n+1$, $m=A-k$, $R=X^A+NX^m-p^e$, and $Q=R/(X-1)$.
Here $m$ is odd, so Remark~\ref{rem:katz-prime-constant}
proves irreducibility. At $p$, the edge of slope $-e/m$ gives
one totally ramified factor of degree $m$, and the other
$k-1$ roots are unramified. At $2$, $R$ is squarefree modulo
$2$; the repeated-root calculation at all other primes away
from $p$ gives trivial inertia or a transposition.
The Greenfield--Drucker trinomial discriminant formula, recalled
in \cite[Theorem~8]{KoleyReddyPrime}, together with
$Q(1)=p^em+k$ and $m>ek$, gives
\[
 v_p(\Disc Q)=
 \begin{cases}e(m-1),&p\nmid m,\\ en,&p\mid m.\end{cases}
\]
Let $H$ be the normal subgroup generated by inertia away from
$p$. If it is not transitive, its orbits have a common size
$b\mid k-1$ by the block argument above. Choose a root $\alpha$
of $Q$. The setwise stabilizer of its $H$-orbit defines a field
$E\subseteq K=\Q(\alpha)$ with
$[K:E]=b$ and $r=[E:\Q]=n/b\geq n/(k-1)$, unramified
outside $p$. Therefore
\[
 b\,v_p(\Disc E)\leq v_p(\Disc K)
 \leq v_p(\Disc Q)\leq en,
 \qquad |\Disc E|^{1/r}\leq p^e\leq17.
\]
Odlyzko's unconditional bound \cite[Theorem~1]{OdlyzkoDiscriminantsII}
gives lower limit at least $22$ for the root discriminants of
number fields whose degrees tend to infinity. This is a
contradiction for fixed $k$ and sufficiently large $n$. Thus $H$ is transitive and
generated by transpositions, so $H=\Sn_n$.
The other degrees have the proper cyclotomic factor already
identified. This proves \eqref{eq:katz-small-prime-frequencies}.
The subfield argument is related to \cite[Theorem~1.2]{Garmi}.
\end{remark}

\subsection{Further exact rational families}
For every fixed even $k\geq2$, set $u_k=(2x^k-1)/(1-x)$. Then
\begin{equation}\label{eq:totientsigned}
 (S(u_k),A(u_k),O(u_k))
 =(\varphi(k)/k,0,1-\varphi(k)/k).
\end{equation}
Its coefficients are $-1$ before degree $k$ and $1$ afterwards.
We combine Schinzel's irreducibility theorem with the preceding
inertia argument. For $N=n+1>k$, put
$R(x)=x^N-2x^k+1=(x-1)(u_k)_n(x)$.
If $d=\gcd(N,k)>1$, the section has the proper cyclotomic factor
$(x^d-1)/(x-1)$. Suppose instead that $\gcd(N,k)=1$.
Schinzel's theorem \cite{Schinzel} makes the quotient by $x-1$
irreducible except when $(N,k)=(7,2)$ or $(7,5)$; see
\cite[p.~5]{FilasetaSolan}. We may therefore assume $N>7$.
Since $k$ is even, $N$ is odd, so the reduction modulo $2$
is squarefree. At an odd prime dividing $Nk(N-k)$, the
reductions of $R$ and $R'$ have no common root. For an odd
prime $p\nmid Nk(N-k)$, a common root
$\alpha\in\overline{\F_p}$ satisfies
\[
 \alpha^k=\frac{N}{2(N-k)},\quad
 \alpha^N=\frac{k}{N-k},\quad
 R''(\alpha)=2k(N-k)\alpha^{k-2}\ne0.
\]
Since $\gcd(N,k)=1$, the first two identities determine at most
one $\alpha$, and the third makes it a double root. All finite
inertia groups are
therefore trivial or generated by a transposition. Their normal
closure is the whole group, since $\Q$ has no nontrivial
extension unramified at all finite primes
\cite[Theorem~4.9]{Milne}. Transitivity gives
$\Sn_n$. Counting $\gcd(n+1,k)=1$ proves
\eqref{eq:totientsigned}.

For the positive family $h_k=(1+x^k)/(1-x)$, Garmi's trinomial
theorem \cite[Theorem~1.1]{Garmi}, in its $|ab|=2$ case, gives
the analogous formula for every integer $k\geq1$:
\begin{equation}\label{eq:totientpositive}
 (S(h_k),A(h_k),O(h_k))
 =(\varphi(k)/k,0,1-\varphi(k)/k).
\end{equation}
Indeed, for $n\geq k$ and $N=n+1$, \eqref{eq:Q} applies.
When $\gcd(N,k)=1$, the only unit-circle root of
$x^N+x^{N-k}-2$ is $1$, and Garmi's theorem gives $\Sn_{N-1}$
for $N>8$. If the gcd exceeds one, a proper cyclotomic factor
remains. For general $k$, this calculation uses Garmi's preprint;
Proposition~\ref{thm:powers2} gives an independent proof for
powers of two, including every degree $n\geq k$.

\begin{remark}\label{rem:katz-even-exponents}
Katz also pointed out the distinction between powers of two and
other even exponents. For $N=1$, formula~\eqref{eq:totientpositive}
gives, for every even $k$,
\[
 S(h_k)=\frac{\varphi(k)}{k}
 =\frac12\prod_{\substack{p\mid k\\p\text{ odd prime}}}
 \left(1-\frac1p\right).
\]
This equals $1/2$ precisely when $k$ is a power of two, and is
strictly smaller otherwise. The odd prime divisors of $k$ give
additional reducible even degrees through the condition
$\gcd(n+1,k)>1$.
\end{remark}

The ratios $\varphi(k)/k$ are dense in $[0,1]$, a classical fact
going back to Euler \cite[Introduction]{ErdosLucaPomerance}.
Indeed, products of $1-1/p$ over successive primes beyond any
fixed threshold tend to zero, with each downward step at most
$1/p$. Stopping at the first crossing of a target in $(0,1)$
proves density.
Thus \eqref{eq:totientpositive} gives a dense set of triples
on the edge $(t,0,1-t)$ for rational functions with positive
bounded integer coefficients. Within this family,
$O(h_k)\in\{0,1\}$ holds exactly when $k=1$.

For an integer $r\geq0$, write
$f^{[r]}=\sum_{j\geq0}a_{j+r}x^j$. Then
\[
 h_k^{[r]}=
 \begin{cases}h_{k-r},&r<k,\\2/(1-x),&r\geq k.\end{cases}
\]
Consequently, deleting a finite prefix need not preserve the
frequency triple.

\subsection{A rational family with other frequency one}
A different mechanism occurs for coefficients with a geometric
progression on each parity class. Odd sections factor, while
even sections have a reciprocal symmetry that preserves pairs
of roots.

\begin{proposition}\label{prop:period2}
For $a,b,c\in\Q^\times$,
\[
 f(x)=\frac{a+bx}{1-cx^2}
 \quad\Longrightarrow\quad (S(f),A(f),O(f))=(0,0,1).
\]
\end{proposition}
\begin{proof}
Odd sections factor as $(a+bx)\sum_{j=0}^m(cx^2)^j$.
Even sections satisfy
$c^m x^{2m}f_{2m}(1/(cx))=f_{2m}(x)$.
If one is irreducible of degree at least four, the involution
$\alpha\mapsto1/(c\alpha)$ has no fixed root, since a fixed root
has degree at most two. Its root pairs form a nontrivial
Galois-invariant block system, excluding $\An_{2m}$ and
$\Sn_{2m}$. Reducible sections and sections with repeated roots are already other.
\end{proof}

This includes every nonzero two-periodic rational coefficient
sequence. For period $d\geq3$, only a weaker conclusion is
immediate. If $f=P(x)/(1-x^d)$, with $\deg P=d-1$ and nonzero
coefficients, every large section of degree $d-1\bmod d$
factors as $P(x)\sum_{j=0}^m x^{dj}$. Its lower other frequency
is at least $1/d$. The remaining classes require further
Galois information.

\subsection{Exponential and logarithm}\label{sec:classes}
Schur's theorem gives
\[
 G_n(e^x)=
 \begin{cases}\An_n,&4\mid n,\\ \Sn_n,&4\nmid n,\end{cases}
 \qquad (S(e^x),A(e^x),O(e^x))=(3/4,1/4,0).
\]
See \cite{Schur,Coleman} and \cite[Theorem~1.1]{RabarisonEtAl}.
With $e_n(x)=\sum_{j=0}^n x^j/j!$, the exact discriminants are
\[
 \Disc(n!e_n)=(-1)^{n(n-1)/2}(n!)^n,\qquad
 \Disc(e_n)=(-1)^{n(n-1)/2}(n!)^{2-n}.
\]

The separate frequencies can change after extending the ground field.
For every fixed number field $F$,
\begin{equation}\label{eq:exponential-base}
 (S_F(e^x),A_F(e^x),O_F(e^x))=
 \begin{cases}
 (1/2,1/2,0),&i\in F,\\
 (3/4,1/4,0),&i\notin F.
 \end{cases}
\end{equation}
Indeed, Proposition~\ref{prop:containment-base} gives alternating
containment in all large degrees. For even $n$, the discriminant
class is $[(-1)^{n/2}]$. For odd $n$, a Bertrand prime
$n/2<p<n$ has $v_p(n!)=1$, so the discriminant has odd
valuation. For large $n$ this prime is unramified in $F$,
excluding an $F$-square. This proves \eqref{eq:exponential-base}
and illustrates why the invariant other frequency does not force
the separate frequencies to be invariant.

For every fixed integer $a>0$, Weinbaum's preprint
\cite[Theorem~1.1]{Weinbaum} proves the density-one result
\[
 E_a(x)=\sum_{j\geq0}\frac{x^j}{(a+j)!},
 \qquad (S(E_a),A(E_a),O(E_a))=(1,0,0).
\]

For $L(x)=1-\log(1-x)$, Shokri et al. proved irreducibility
and alternating containment in every degree \cite{ShokriEtAl};
see also \cite[Section~1]{CullinanGajekLeonard}. Hence $O(L)=0$.
Yamamura conjectured that every section has group $\Sn_n$.
The symmetric group is known for every $n\equiv0,2,3\pmod4$
\cite[Theorem~1]{CullinanGajekLeonard}, so
\[
 \liminf_{N\to\infty}s_L(N)\geq3/4,\qquad
 \limsup_{N\to\infty}a_L(N)\leq1/4.
\]
Convergence of the first two frequencies is equivalent to the
existence of a square-discriminant density. Cullinan and
Gajek-Leonard also prove symmetry in degree $mq$ for each
fixed $m$ and all sufficiently large primes $q$
\cite[Theorems~1 and~3]{CullinanGajekLeonard}. These families do not
by themselves determine a density in the degree variable.

\subsection{Factorial denominators and bounded multipliers}
The next result combines Allen--Filaseta's irreducibility theorems
with explicit Newton polygons. It includes two Mittag--Leffler
families and permits arbitrary bounded nonzero integer multipliers.

\begin{proposition}\label{prop:mittag}\label{cor:bounded}
Let $B\geq1$ be an integer, let $(b_j)$ be nonzero integers with
$|b_0|=1$ and $|b_j|\leq B$, and let $F$ be a number field of
degree $d_F$. Put $B_F=\min\{d_F+1,2R_F\}$. For an integer $m\geq1$, set
\[
 N_1=\max\{50,4m,2B,B_F\}.
\]
The degree-$n$ section of $\sum_{j\geq0}b_jx^j/(mj)!$ has
Galois group containing $\An_n$ over $F$ for every $n\geq N_1$.

For $m\geq2$, put
\[
 N_2=\left\lceil\max\left\{
 179386,4m+1,2B,2\exp((2m)^{1/3}),B_F
 \right\}\right\rceil.
\]
Write $u_{(r)}$ for the largest divisor of a positive integer $u$
coprime to $r$, and define
\[
 \mathcal E_{m,B}=\{n\geq1:
 (mn+1)_{(2)}\leq B\ \text{or}\ (mn(mn+1))_{(6)}\leq B\}.
\]
The degree-$n$ section of $\sum_{j\geq0}b_jx^j/(mj+1)!$ has
Galois group containing $\An_n$ over $F$ whenever
$n\geq N_2$ and $n\notin\mathcal E_{m,B}$. Moreover, for
$X\geq1$, writing $\log_r x=(\log x)/(\log r)$, we have
\[
 \#(\mathcal E_{m,B}\cap[1,X])
 \leq B\bigl(1+\lfloor\log_2(mX+1)\rfloor\bigr)
 +2B\bigl(1+\lfloor\log_3(mX+1)\rfloor\bigr).
\]
For $m=2,3$, one may instead take
$N_2=\max\{50,4m+1,2B,B_F\}$.
If $B=1$ and $m$ is even, the second conclusion holds for
every $n\geq N_2$. In particular, both families have $O_F=0$.
\end{proposition}
\begin{proof}
Let $P_n$ denote the relevant section and set $D=mn$.
Write $P_n(x^m)=\sum_{i=0}^{D}a_ix^i/i!$ in the first
family and $P_n(x^m)=\sum_{i=0}^{D}a_ix^i/(i+1)!$ in the
second. In both cases, $a_{mj}=b_j$, and the remaining
$a_i$ are zero.
Thus Allen--Filaseta's theorems apply without a restriction on
the internal multipliers \cite[Theorems~1 and~2]{AllenFilaseta}.
For the first family, $D\geq50$ and $|b_n|\leq B<D$, so their
first theorem gives irreducibility. Its only exceptional total
degrees are $6$ and $10$. For the second family, their second
theorem gives irreducibility whenever $n\notin\mathcal E_{m,B}$.
In both cases, irreducibility of $P_n(x^m)$ implies that of $P_n$.

For $n\geq N_1$, Nagura's theorem supplies a prime
$n/2<p<3n/5<n-2$; at $n=50$ one may take $p=29$.
Our bounds imply $p>m,B$ and $p^2>mn$. Since $p>B$, all
$b_j$ are $p$-adic units. The coefficient valuations in
the first family are therefore $-\lfloor mj/p\rfloor$.
The line $y=-mx/p$ lies below all coefficient points, with
equality precisely at the indices $j=0,p$. It gives a Newton
edge of slope $-m/p$, whose reduced denominator is $p$.

For the second family, Dusart's explicit prime interval
\cite[Proposition~5.4]{DusartExplicit} supplies, for every
$x\geq89693$, a prime $x<p\leq x(1+1/\log^3x)$.
At $x=n/2$ our choice of $N_2$ gives
\[
 \frac n2<p\leq\frac n2\left(1+\frac1{2m}\right)
 <\frac{mn}{2m-1}<n-2.
\]
Also $p>m,B$ and $p^2>mn+1$. Choose
$t\in\{1,\ldots,m-1\}$ with $tp\equiv1\pmod m$ and put
$j_0=(tp-1)/m$. The coefficient valuations are
$-\lfloor(mj+1)/p\rfloor$. The line $y=-(mx+1)/p$ lies
below the coefficient points, with equality exactly when
$j\equiv j_0\pmod p$. Since $0\leq j_0<p$, $2p>n$, and
$j_0+p<(2m-1)p/m<n$, its contact indices are precisely
$j_0,j_0+p$. Thus it gives another Newton edge of slope
$-m/p$ and reduced denominator $p$.
For $m=2,3$, Nagura gives
$n/2<p<3n/5\leq mn/(2m-1)$, so the same argument applies
with the smaller stated threshold.

Lemma~\ref{lem:newton} now gives alternating containment over
$\Q$ in each irreducible degree under consideration.
If $n>d_F$, Proposition~\ref{prop:containment-base} gives
the same conclusion over $F$. If $n\geq2R_F$, the prime
$p>n/2$ is unramified in $F$. Its Newton edge forces $p$
to divide the inertia-group order, and an element of order
$p$ is a single $p$-cycle because $2p>n$.
Lemma~\ref{lem:odd-inertia-base}(2) then gives alternating
containment over $F$. This proves the stated minimum $B_F$.

For the exceptional count, the first condition has the form
$mn+1=\delta2^u$ with $1\leq\delta\leq B$. Under the second,
the odd member of $mn,mn+1$ equals $\delta3^v$ for some
$1\leq\delta\leq B$, so $mn=\delta3^v$ or $\delta3^v-1$.
Counting the possible exponents gives the displayed bound.
Finally, when $|b_n|=1$ and $D>8$, the discussion following
\cite[Theorem~2]{AllenFilaseta} leaves only $D+1$ a power of two
as a possible failure. For even $m$, the number $D+1>1$ is odd,
so this case does not occur.
\end{proof}

In particular,
\[
 E_{m,1}(x)=\sum_{j\geq0}\frac{x^j}{(mj)!},\qquad
 E_{m,2}(x)=\sum_{j\geq0}\frac{x^j}{(mj+1)!}
\]
have $O_F=0$ for $m\geq1$ and $m\geq2$, respectively.
Their separate symmetric and alternating frequencies reduce to
a square-discriminant density. The folded trigonometric series
$\cos\sqrt{x}=E_{2,1}(-x)$ and
$\sin\sqrt{x}/\sqrt{x}=E_{2,2}(-x)$, with value $1$ at $x=0$,
are examples; folding
removes the zero coefficients of sine and cosine. The case
$m=1$ of $E_{m,2}$ is the proper exponential shift already
discussed.

\subsection{Reciprocal factorial powers}
For a fixed integer $k\geq1$, put
\[
 F_k(x)=\sum_{j\geq0}\frac{x^j}{(j!)^k}
 ={}_0F_{k-1}(;1,\ldots,1;x).
\]
For $n\geq\max\{50,2k\}$, irreducibility of its section over
$\Q$ implies alternating containment over $\Q$. Nagura's theorem
gives $n/2<p<3n/5<n-2$ with $p>k$. Its Newton polygon has the edge
$(0,0)$ to $(p,-k)$, whose reduced slope denominator is $p$.
Lemma~\ref{lem:newton} proves the assertion. Over a number field
$F$, the same containment follows for
$n\geq\max\{50,2k,B_F\}$, where
$B_F=\min\{[F:\Q]+1,2R_F\}$, by the same index or
ramification argument.
Consequently, for every fixed $F$, the other degrees eventually
coincide with the degrees in which the section is reducible over
$\Q$. Thus $O_F(F_k)$ exists if and only if these reducible
degrees have a natural density, and it equals that density.
In particular, $O_F(F_k)$ exists and lies in $\{0,1\}$ precisely
when that density is zero or one. The full triple converges
if and only if, in addition,
the irreducible sections whose discriminant is a square in $F$
have a density in the set of all degrees.
For $k=2$ the series is the modified Bessel function
$I_0(2\sqrt{x})$. The remaining arithmetic input is the density
of its irreducible sections.

The same exact reduction applies to
$1+\operatorname{Li}_k(x)=1+\sum_{j\geq1}x^j/j^k$, with fixed
integer $k\geq1$. For $n/2<p<n-2$ and $p>k$, its coefficient
valuations are $-k$ at $j=p$ and zero elsewhere.
The edge $(0,0)$ to $(p,-k)$ again supplies the prime cycle,
with the same explicit degree bounds.
Here $k=1$ is the logarithm discussed above.

\section{Frequencies and effective constructions}\label{sec:consequences}

We first express the frequency problem through alternating
containment and discriminant square classes. We then draw the
consequences of simultaneous prescription and consider effective
questions.

\subsection{Two arithmetic means}\label{sec:structured}
Put $\iota_n=C(f_n)$ for $n\geq8$, and $\iota_n=0$ for smaller $n$.
For a number field $F$, define
\[
 D_{n,F}=\ind_{\{\Disc(f_n)\in F^{\times2}\}},\qquad
 \theta_N=\frac1N\sum_{n\leq N}\iota_n,\qquad
 \alpha_{F,N}=\frac1N\sum_{n\leq N}\iota_nD_{n,F}.
\]
The sums start at $n=1$, and zero is excluded from $F^{\times2}$.
Write $\alpha_N=\alpha_{\Q,N}$.
The first mean measures alternating containment; the second measures
the square-discriminant degrees among those sections.

\begin{proposition}\label{thm:two}
For any fixed number field $F$, all three frequencies over $F$
exist if and only if $\theta_N$ and $\alpha_{F,N}$ converge.
If their limits are $\theta,\alpha$, then
\begin{equation}\label{eq:triple}
 (S_F(f),A_F(f),O_F(f))=(\theta-\alpha,\alpha,1-\theta).
\end{equation}
Independently of the other limits, $O_F(f)$ exists if and only
if $\theta_N$ converges.
\end{proposition}
\begin{proof}
By Propositions~\ref{prop:recognition} and
\ref{prop:containment-base}, for all sufficiently large $n$,
\[
 \ind_{\{\Gal_F(f_n)=\Sn_n\}}=\iota_n(1-D_{n,F}),\qquad
 \ind_{\{\Gal_F(f_n)=\An_n\}}=\iota_nD_{n,F}.
\]
For a separable section, a subgroup containing $\An_n$ is
$\An_n$ or $\Sn_n$, and its discriminant is a square in $F$
exactly when the root action is even. For a nonseparable section,
both displayed indicators and $\iota_n$ are zero. Thus the other
indicator is $1-\iota_n$ in either case. Averaging and discarding
the finitely many initial degrees proves the result.
\end{proof}

The criterion replaces full group determination by irreducibility,
a modular factorization witness, and a square test. The existence
of the resulting means still requires information about the family.
At the endpoints, convergence can be tested by comparing pairs of
containment indicators.

\begin{corollary}\label{thm:energy}
Put $H_N=N^{-2}\sum_{1\leq m,n\leq N}|\iota_m-\iota_n|$.
For any fixed number field $F$,
\[
 O_F(f)\text{ exists and lies in }\{0,1\}
 \quad\Longleftrightarrow\quad H_N\longrightarrow0.
\]
Moreover, all three frequencies exist with $O_F(f)\in\{0,1\}$
if and only if $H_N\to0$ and $\alpha_{F,N}$ converges.
\end{corollary}
\begin{proof}
Counting unequal ordered pairs gives
$H_N=2\theta_N(1-\theta_N)$. If $H_N\to0$, then eventually
$\theta_N\in[0,1/4)\cup(3/4,1]$. Since
$|\theta_{N+1}-\theta_N|\leq1/(N+1)$, it cannot keep switching
between these components. It stays in one and tends to its
endpoint. The converse and the last assertion follow from
Proposition~\ref{thm:two}.
\end{proof}

In particular, if alternating containment holds in density one,
then $O_F(f)=0$, and the other two frequencies converge exactly
when the $F$-square discriminant degrees have a density $\delta$.
The triple is then $(1-\delta,\delta,0)$. More generally, if
irreducibility over $F$ implies alternating containment over $F$
outside a density-zero set, the other degrees over $F$ agree,
up to density zero, with the degrees reducible over $F$.
This reduces existence and the endpoint property of $O_F$ to
the corresponding reducibility density. Full convergence also
requires the density of $F$-square discriminants among sections
irreducible over $F$.

When the discriminant square class is a rational function on each
of finitely many progressions, quantitative Hilbert irreducibility
reduces its square values to the progressions on which that function
is itself a square.

\begin{proposition}\label{prop:squareclass}
Fix $q\geq1$. Suppose, outside a density-zero set and finitely
many zeros or poles, that
\[
 [\Disc(f_n)]=[R_r(n)]\quad(n\equiv r\pmod q),\qquad
 R_r(T)\in\Q(T)^\times,
\]
where brackets denote rational square classes. Put
$I=\{r\bmod q:R_r\in\Q(T)^{\times2}\}$. Then
\[
 \alpha_N-\frac1N
 \sum_{\substack{n\leq N\\n\bmod q\in I}}\iota_n\longrightarrow0.
\]
If alternating containment holds in density one, the triple
over $\Q$ is $(1-|I|/q,|I|/q,0)$. If $I$ is empty, then
$A(f)=0$ without a containment hypothesis.
\end{proposition}
\begin{proof}
A square rational function has square values wherever defined
and nonzero. Otherwise $Y^2-R_r(qT+r)$ is irreducible over
$\Q(T)$, and its integer specializations with a rational root
form a thin set of size $O(\sqrt N\log N)$ up to $N$,
by quantitative Hilbert irreducibility
\cite[Theorem~3.4.4]{Serre}. Summing over the finitely many
classes and applying the indicator identities proves the result.
\end{proof}

\subsection{Cluster sets and coefficient shifts}

The prescription theorem reduces the frequency questions to the
counting function of the set of symmetric degrees.

\begin{corollary}\label{cor:questions}
For every $0\leq\alpha\leq\beta\leq1$, a function in
Theorem~\ref{thm:main} can be chosen so that the set of subsequential
limits of $(s_f(N),a_f(N),o_f(N))$ is exactly
\begin{equation}\label{eq:cluster-set}
 \{(t,0,1-t):\alpha\leq t\leq\beta\}.
\end{equation}
For rational $\alpha,\beta$ and computable coefficient bounds, the
coefficients can be chosen computably. In particular, every
$(\delta,0,1-\delta)$, $0\leq\delta\leq1$, occurs as a frequency
triple, and computable examples have lower symmetric frequency zero
and upper symmetric frequency one.
\end{corollary}

\begin{proof}
For the function associated with $B$, the group prescription gives,
for $N\geq3$,
\begin{equation}\label{eq:counts}
 s_f(N)=\frac{\#(B\cap[3,N])}{N},\qquad
 a_f(N)=0,\qquad
 o_f(N)=\frac{N-2}{N}-s_f(N).
\end{equation}
Indeed, $(n-1)!<n!/2$ for $n\geq3$, so the point stabilizer is
neither $\Sn_n$ nor $\An_n$, even as an abstract group.

When $\alpha=\beta=\delta$, take
\[
 B=\{n\geq3:\lfloor\delta n\rfloor-
                      \lfloor\delta(n-1)\rfloor=1\}.
\]
Its counting function is $\delta N+O(1)$. When $\alpha<\beta$,
put $\Delta=\beta-\alpha$ and start a binary sequence with a single
zero. At stage $j\geq1$, append ones until its
running average is at least
$u_j=\beta-\Delta/(j+2)$, then append zeros until that average
is at most $\ell_j=\alpha+\Delta/(j+2)$.
Since $0<\ell_j<u_j<1$, every stage terminates. Both runs are
nonempty at every stage, so their endpoint indices tend to infinity.
Each change of average has absolute value at most $1/N$ at index
$N$, so the overshoots at these endpoints tend to zero.
The averages within a run lie between its endpoint averages.
Their lower and upper limits are therefore $\alpha$ and $\beta$,
and every intermediate value is a subsequential limit. Let $B$
consist of the indices at least three at which the sequence equals
one. Removing its first two entries does not change these limits.
Equation~\eqref{eq:counts} proves \eqref{eq:cluster-set}.

For rational endpoints the construction decides membership in $B$
using rational arithmetic. The computable assertion follows from
Theorem~\ref{thm:main}. Taking $\alpha=\beta=1/2$ disproves the
zero--one assertion, and taking $(\alpha,\beta)=(0,1)$ disproves
universal convergence.
\end{proof}

For $r\geq1$, the degree-$d$ Taylor polynomial of $f^{[r]}$ is
$f_{r,r+d}$. Thus every positive shift has full symmetric groups
in all degrees $d\geq2$, order zero, and simple negative zeros.

Joint linear disjointness gives a uniform bound on how many segment
groups can change after extending the ground field.

\begin{corollary}\label{cor:base-change}
Fix a function from Theorem~\ref{thm:main}. For every number
field $F$, the root permutation group of $f_{r,s}$ over $F$
equals its group over $\Q$ for all but at most
\[
 \bigl\lfloor\log_2[F:\Q]\bigr\rfloor
\]
pairs $(r,s)$ with $0\leq r\leq s-2$.
In particular, the same function gives the same limiting
frequencies, or the same failure of convergence, over every
number field.
\end{corollary}

\begin{proof}
Put $D_{r,s}=K_{r,s}\cap F$. Since $K_{r,s}/\Q$ is Galois,
restriction identifies its group over $F$ with
$\Gal(K_{r,s}/D_{r,s})$. The group changes exactly when
$D_{r,s}$ is larger than $\Q$.
For any finite collection $I$ of affected pairs, joint
linear disjointness of the $K_{r,s}$ implies joint linear
disjointness of their subfields $D_{r,s}$. All these subfields
lie in $F$, and therefore
\[
 2^{|I|}\leq
 \prod_{(r,s)\in I}[D_{r,s}:\Q]
 =\left[\prod_{(r,s)\in I}D_{r,s}:\Q\right]\leq[F:\Q].
\]
This proves the bound. Only finitely many Taylor-polynomial
groups change, so all the frequency conclusions are preserved.
\end{proof}

\subsection{Preserving finite initial data}
\label{sec:prefix}

The initial normalization $a_0=a_1=1$ is convenient but is not
needed for the Galois prescription. In particular, no finite
initial list of positive rational coefficients forces limiting
Galois frequencies in the unrestricted class.

\begin{proposition}\label{prop:prefix}
Let $m\geq1$, and fix $a_0,\ldots,a_m\in\Q_{>0}$.
Let $B\subseteq\{m+2,m+3,\ldots\}$, and let
$\varepsilon_n>0$ for $n>m$. There is an entire extension
\[
 f(z)=\sum_{j=0}^m a_jz^j+\sum_{n>m}a_nz^n,
 \qquad a_n\in\Q_{>0},
\]
of order zero, with
$0<a_n<\min\{\varepsilon_n,2^{-n^2}\}$ for $n>m$, such that
\eqref{eq:pattern} holds for every $n\geq m+2$.
These Taylor polynomials are separable, and in the point-stabilizer
case their unique rational root is a negative integer. Moreover,
\[
 \Gal(K_{r,n}/\Q)=\Sn_{n-r}
 \qquad(n\geq m+2,\ 1\leq r\leq n-2).
\]
The whole family
$\{K_{r,n}:n\geq m+2,\ 0\leq r\leq n-2\}$ is jointly linearly
disjoint and may be required to be jointly disjoint from any fixed
finite extension of $\Q$.

If the prefix satisfies $a_j^2>4a_{j-1}a_{j+1}$ for $1\leq j<m$,
the extension can satisfy these inequalities for every $j\geq1$;
then all the zero assertions of Theorem~\ref{thm:main} hold.
For decidable $B$ and computable positive bounds the extension
can be chosen computably.
\end{proposition}

\begin{proof}
For $0\leq r\leq m$, form
$g_{r,m+1}(X)=\sum_{j=r}^m a_jX^{m+1-j}$.
Choose $a_{m+1}=t>0$ rational, as small as required, such that
\[
 g_{r,m+2}(X)=Xg_{r,m+1}(X)+tX\qquad(0\leq r\leq m)
\]
are Morse and have pairwise disjoint critical-value sets.
The polynomials $Xg_{r,m+1}$ have distinct degrees, so
Lemma~\ref{lem:morse} excludes only finitely many values of $t$.
We may also exclude the finitely many values for which
$g_{0,m+1}+t$ has a repeated root.
Starting at $n=m+2$, the construction in
Subsection~\ref{sec:construction} now applies. Its normalization
by the leading coefficient $a_r$ in each factor accommodates
the arbitrary initial coefficient $a_0$.

At every new degree, the product specialization gives the
asserted groups for all proper segments. Include the fixed extension
and all preceding segment splitting fields in $E$ at each stage.
This gives joint disjointness for the entire new family.
The coefficient bound gives order zero, since a finite initial
polynomial does not affect the estimate
$\log M_f(R)=O((\log R)^2)$. If the prefix satisfies the strict
coefficient inequalities, impose also
$a_n<a_{n-1}^2/(4a_{n-2})$ at every new step, including the
choice of $a_{m+1}$. Lemma~\ref{lem:hutchinson} then applies.
The first coefficient $t$ can be found by an exact search using
the resultant tests in Lemma~\ref{lem:morse}; subsequent coefficients
are computable by Proposition~\ref{prop:computable}.
\end{proof}

The extra degree in Proposition~\ref{prop:prefix} is sometimes
necessary. For a composite integer $d\geq4$, take the positive
prefix for which
\[
 g_d(X)=(X+1)^d-1.
\]
For every parameter $t$ giving a separable polynomial,
$g_d(X)+t$ is, after translation, a binomial $Y^d-(1-t)$.
If it is irreducible, the Galois action preserves the nontrivial
partition of its roots into fibers of $Y\mapsto Y^a$, where
$d=ab$ with $a,b>1$; if it is reducible, the action is
intransitive. In either case it cannot be the natural action
of $\Sn_d$. Thus an arbitrary positive prefix need not admit a
full symmetric group at the very next degree.

Preserving a sufficiently long prefix also gives approximation on
any fixed disk, with an arbitrary frequency cluster set of the form
\eqref{eq:cluster-set}.

\begin{corollary}\label{cor:approximation}
Let $\Phi(z)=\sum_{j\geq0}b_jz^j$ be entire with
$b_j\in\Q_{>0}$. Given $R>0$, $\epsilon>0$, and
$0\leq\alpha\leq\beta\leq1$, there is an entire function $f$
with positive rational coefficients and order zero such that
\[
 \max_{|z|\leq R}|f(z)-\Phi(z)|<\epsilon
\]
and the frequency-triple cluster set of $f$ is
\eqref{eq:cluster-set}. Any prescribed finite number of the
initial coefficients of $\Phi$ may be retained.
\end{corollary}

\begin{proof}
Choose a sufficiently long Taylor polynomial of $\Phi$ so that its
omitted tail on $|z|\leq R$ is smaller than $\epsilon/2$, and
so that it contains all the coefficients to be retained.
Apply Proposition~\ref{prop:prefix} to this prefix, choosing
the new bounds so that $\sum_{n>m}\varepsilon_nR^n<\epsilon/2$.
Use a set $B$ with lower and upper densities $\alpha$ and $\beta$
as in the proof of Corollary~\ref{cor:questions}. The finitely many
initial degrees do not change the cluster set.
\end{proof}

\subsection{Uniform computability and decision problems}\label{sec:computability}

We use the promise convention of Subsection~\ref{sec:bounded}.
The inputs below are programs returning exact rational coefficients;
the constructions always produce total programs satisfying the
stated analytic and arithmetic promises.
Uniformity in the prescribed set $B$ gives the following
undecidability statements.

\begin{proposition}\label{thm:undecidable}
There is no algorithm which, from a program computing the
exact rational coefficients of a series, decides whether all
three frequencies converge. This remains true under the promise
of strictly positive coefficients and an entire function of order
zero. Neither convergence nor nonconvergence is semidecidable
under this promise.

Even under the additional promise that all three frequencies
exist, the property $O(f)\in\{0,1\}$ is undecidable, and neither
this property nor its complement is semidecidable.
All these assertions remain valid within the functions supplied by
Theorem~\ref{thm:main}, retaining all its real-zero, proper-segment,
and disjointness properties. They also hold over every fixed number
field.
\end{proposition}

\begin{proof}
Use the uniform algorithm of Proposition~\ref{prop:computable}
with fixed computable bounds. Put $M_j=2^{2^j}$ and
\[
 B_0=\bigcup_{j\geq0}\bigl([M_{2j},M_{2j+1})\cap\Z_{\geq3}\bigr).
\]
This set is computable. Since $M_{j+1}/M_j\to\infty$, its
lower and upper densities are zero and one.
Given a machine $e$, at input $n\geq3$ run it for $n$ steps.
If it has not halted, use the label of $B_0$; if it has
halted, include $n$. This defines a computable set $B_e$,
uniformly in $e$. Its density exists exactly when $e$ halts.
Interchanging the two rules makes its density exist exactly
when $e$ never halts. Theorem~\ref{thm:main}
transfers both reductions to the three frequencies.
The halting problem is undecidable and its complement is not
semidecidable, proving all assertions in the first paragraph.

For the second paragraph, use all degrees until the machine
halts and even degrees thereafter. The resulting triples are
$(1,0,0)$ if it never halts and $(1/2,0,1/2)$ if it halts.
Every constructed series has all three limits. Reversing the
two rules reverses the endpoint property. The same two
halting reductions prove the claims. Corollary~\ref{cor:base-change}
preserves the frequency conclusions over every fixed number field.
\end{proof}

A real number is \emph{limit-computable}, or $\Delta^0_2$, if it
is a limit of a computable sequence of rational numbers. Those
in $[0,1]$ are exactly the densities of computable sets
\cite[Theorem~2.21]{JockuschSchupp}. The prescription theorem
transfers this description to Galois frequencies, while retaining
its analytic and field-theoretic conclusions. For completeness,
we include the elementary density construction.

\begin{proposition}
\label{thm:attainable}
For $\delta\in[0,1]$, the following are equivalent:
\begin{enumerate}
\item $\delta$ is a limit of a computable sequence of rational numbers;
\item $\delta=S(f)$ for some series with computable rational
coefficients for which this limit exists;
\item there is a function satisfying every conclusion of
Theorem~\ref{thm:main}, with computable coefficients,
whose triple is $(\delta,0,1-\delta)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Condition (iii) implies (ii). For (ii) implies (i), the exact
label procedure following Proposition~\ref{prop:computable}
computes each rational average $s_f(N)$.
For (i) implies (iii), choose computable $q_n\in[0,1]$
tending to $\delta$, put $K_0=0$, and set
\[
 b_n=\ind_{\{K_{n-1}<nq_n\}},\qquad K_n=K_{n-1}+b_n.
\]
Then $K_n/n\to\delta$. Indeed, fix $\varepsilon>0$, put
$l=\max(0,\delta-\varepsilon)$ and
$u=\min(1,\delta+\varepsilon)$, and take $n_0$ after which
$l\leq q_n\leq u$. Choose $K\geq1$ covering the initial
discrepancy. Induction gives $ln-K\leq K_n\leq un+K$.
If $b_n=0$, the lower bound follows from
$K_n\geq nq_n\geq ln$, and the upper bound follows by
induction. If $b_n=1$, the upper bound follows from
$K_n<nq_n+1\leq un+1$, and the lower bound follows by
induction and $l\leq1$.
Divide by $n$ and then let $\varepsilon\downarrow0$.
Apply Theorem~\ref{thm:main}, with fixed computable bounds, to
$B=\{n\geq3:b_n=1\}$.
\end{proof}

This gives an exact description of attainable limits on the edge
$A=0$. Prescribing arbitrary ternary degree patterns, or arbitrary
frequency triples, remains a separate problem.

\subsection{Automatic Galois labels}

Assume an automaton for the \emph{Galois labels}
$\lambda(n)\in\{S,A,O\}$. Automatic coefficients alone do not
give this hypothesis. Density criteria for automatic sets are
classical \cite{Peter,Bell}; the following matrix version is
convenient here.

Extend the labels arbitrarily to $n=0,1,2$; finite modifications
preserve automaticity. Let $q\geq2$, and let a finite deterministic
automaton with output read base-$q$ digits from most significant
to least significant. We may adjoin a new initial state $s_0$
with a loop on digit zero and, on each nonzero digit, the same
transition as the old initial state. Thus leading zeros do not
change the output at positive integers; give $s_0$ the output
assigned to zero. Delete unreachable states. These operations
are effective and preserve all the chosen labels.
If there are $s$ states, let
\[
 P_{ij}=\frac{\#\{d\in\{0,\ldots,q-1\}:\delta(i,d)=j\}}q,
\]
and let $V$ be the $s$ by $3$ output-indicator matrix, with columns
$S,A,O$. Write $\mathbf e$ for the all-ones column vector of
length $s$. Put $d=\operatorname{lcm}(1,\ldots,s)$ and
$L=\lim_{k\to\infty}P^{dk}$. Each recurrent class of $P$ has
period dividing $d$, so the recurrent classes of $P^d$ are
aperiodic and the limit exists. Its entries are computable
rational numbers: solve the rational linear systems for the
stationary distribution in each recurrent class of $P^d$ and
for the probabilities of reaching those classes from transient
states. These matrices give a finite, exact test for convergence.

\begin{proposition}\label{thm:automatic}
All three natural label frequencies exist if and only if every
row of $LV$ is the same vector $v$. That vector is their triple.
The other frequency exists and is zero or one if and only if
its column in $LV$ is constantly zero or constantly one.
\end{proposition}

\begin{proof}
A prefix reaching state $i$ represents an integer $a$.
Appending all $q^k$ suffixes gives the interval
$[aq^k,(a+1)q^k)$, whose average is $(P^kV)_i$.
Global prefix counts $Nv+o(N)$ imply, by subtraction at the two
endpoints, convergence of this average to $v$. The initial state
uses $[0,q^k)$. Necessity follows.

If $LV=\mathbf e v$, then
$P^{dk+t}V\to P^t\mathbf e v=\mathbf e v$ for
each $0\leq t<d$. Thus every row of $P^kV$ tends to $v$.
Decompose $[0,N)$ into base-$q$ prefix intervals, at most
$q-1$ per scale. For fixed $K$, intervals shorter than $q^K$
have total length at most $q^K$; larger intervals have averages
uniformly close to $v$ once $K$ is large. Divide by $N$.
The single-column argument proves the endpoint statement.
\end{proof}

The endpoint condition says, respectively, that no reachable
recurrent state has output $O$, or every reachable recurrent
state does. When $O=0$, the first two columns still need their
convergence test. Periodic labels give the proportions of
residue classes. Automatic labels need not converge: positive
integers of even binary length have lower density $1/3$ and
upper density $2/3$ \cite{Bell}. The prescribed-pattern theorem
realizes this as the symmetric-degree set of an order-zero
entire function.

\subsection{Further questions}\label{sec:scope}
The prescription theorem and bounded-coefficient construction settle the
universal convergence and zero--one assertions in the Katz--Rivin
questions. A structural description of the series with convergent
frequencies remains open. Section~\ref{sec:consequences} reduces
the problem to two arithmetic means, while the undecidability
results rule out a uniform algorithm on programs for arbitrary
nonzero rational coefficients, and even for the existence of the other
frequency over a fixed finite alphabet. Specific coefficient
families can nevertheless admit precise answers, as
Theorems~\ref{thm:reciprocal}--\ref{thm:catalan} show.

\textbf{Classical sections and smaller thresholds.}
Theorems~\ref{thm:central} and \ref{thm:catalan} determine the
central-binomial and Catalan groups in every degree. Sun's
additional bound $n^2+n+5$ for the least prime at which the monic
reciprocal $x^nP_n(1/x)$ has irreducible reduction remains open
\cite[part~(i)]{SunCatalan}.
For general nonintegral binomial exponents, the degrees below
the threshold remain to be classified uniformly in the parameter.
It would also be useful to sharpen the bounds
\eqref{eq:explicit-threshold} and \eqref{eq:half-threshold}
and to obtain a two-cycle criterion adapted to these inertia
elements without using the classification of finite simple groups.
Another quantitative question is to make the implied constant
in \eqref{eq:reciprocalcount} numerical. An explicit containment
threshold alone does not supply a numerical constant in the
quadratic-large-sieve estimate.

\textbf{The logarithmic discriminant.}
Yamamura's conjecture asks for symmetry in every degree for
$1+x+x^2/2+\cdots+x^n/n$. Since alternating containment is
known, proving that square discriminants occur in density zero
would already determine the frequency triple as $(1,0,0)$.
The results of \cite{CullinanGajekLeonard} for degrees $n=mq$
with fixed $m$ and $q$ prime do not by themselves give density
one among all degrees. Theorem~\ref{thm:reciprocal} uses a
nonintegral parameter to obtain a unique denominator divisible
by a prime $p>n$; this argument does not apply to the logarithm.
Square-discriminant densities also remain to be determined in
general for the factorial-denominator families of
Proposition~\ref{prop:mittag}.

\textbf{Rational functions.}
Do all three frequencies converge for every rational function
with nonzero Taylor coefficients? The examples in
Section~\ref{sec:rational} show that the other frequency need
not be an endpoint. Even the class $f(x)=P(x)/(1-x)$ is a
natural general problem: if $n\geq\deg P$ and $P(1)\ne0$, then
\[
 (1-x)f_n(x)=P(x)-P(1)x^{n+1}.
\]
This connects the question to sparse polynomials with a growing
exponent. The finite-alphabet construction varies the coefficients
in long blocks and does not decide convergence for a fixed
rational generating function.

\textbf{Irreducible nonconvergence and alternating prescriptions.}
Can the frequencies fail to converge when every sufficiently
large section is irreducible? Our nonconvergent examples obtain
other degrees through rational or cyclotomic factors. An
irreducible example would require compatible alternating groups
or other proper transitive groups in a suitable collection of
degrees; oscillation between symmetric and alternating groups
would already suffice. More generally,
can one prescribe alternating groups as well as symmetric and
other groups in one Taylor sequence?

There is a concrete limitation to the one-parameter method in
Section~\ref{sec:preliminaries}. If $g\in\Q[X]$ is Morse of
degree $n$, then $D(T)=\Disc_X(g(X)+T)$ is squarefree of degree
$n-1$: its simple zeros are the negatives of the distinct
critical values. The smooth projective model of $Y^2=D(T)$
has genus $\lfloor(n-2)/2\rfloor$. For $n\geq6$, Faltings's
theorem \cite{Faltings} therefore leaves only finitely many
rational parameters with square discriminant. Thus, for a fixed
Morse prefix, the argument cannot supply alternating
specializations at arbitrarily small nonzero parameters.
An alternating prescription may require additional parameters
or a different generic group.

\appendix
\section{Explicit prime estimates}\label{sec:explicit}
We give the explicit estimates used in Lemma~\ref{two:lem:primes}
and then prove the smaller threshold for half-integral parameters.
The argument first counts primes in one progression and then
subtracts the primes for which a prescribed divisor divides the
special index. We use $\varphi$ for Euler's totient function and
\[
 \theta(x;q,a)=\sum_{\substack{p\leq x\\p\equiv a\pmod q}}\log p.
\]
The inputs are an explicit prime estimate in a fixed progression
and the interval Brun--Titchmarsh inequality.

\subsection{The general bound}
\begin{proof}[Proof of Lemma~\ref{two:lem:primes}]
We have
\[
 L\geq\max\{60,Q\},\qquad
 \frac3{16}\leq\kappa\leq\frac Q8.
\]
The explicit prime estimate of Bennett, Martin, O'Bryant, and
Rechnitzer \cite[Theorem~1.2 and equations~(1.10)--(1.11)]{BMOR}
gives, in a weakened form valid for every $Q\geq3$,
\begin{equation}\label{two:eq:BMOR}
 \left|\theta(x;Q,\rho)-\frac{x}{\varphi(Q)}\right|
 <\frac{x}{160\log x}
\end{equation}
for $x\geq x_0(Q)$, where
\[
 x_0(Q)=\begin{cases}
 8\cdot10^9,&Q\leq10^5,\\
 \exp(0.03\sqrt Q\,\log^3Q),&Q>10^5.
 \end{cases}
\]
Our lower bound on $n$ ensures $U>x_0(Q)$. For $Q\leq10^5$,
use $U>n\geq e^{60}$. For $Q>10^5$, the function
$(\log Q)^3/\sqrt Q$ decreases, and
\[
 \frac{0.03\log^3(10^5)}{\sqrt{10^5}}
 <\frac{0.03\cdot12^3}{300}<1,
\]
so $0.03\sqrt Q\log^3Q<Q\leq L$.

For $L\geq60$ and $Q\leq L$, elementary monotonicity gives
\begin{equation}\label{two:eq:logs}
 \log Q\leq L/10,\qquad
 \log(600Q)\leq L/4,\qquad
 \log(6Q)\leq L/8.
\end{equation}
Each follows by replacing $Q$ with $L$ and checking the
endpoint $L=60$; the corresponding linear function minus the
logarithm increases thereafter. Since $\log U>L$,
$\log V\leq L+\log Q\leq11L/10$, and $U+V=13W$, we obtain
\begin{align*}
 |\mathcal P|
 &\geq\frac{\theta(V;Q,\rho)-\theta(U;Q,\rho)}{\log V}\\
 &>\frac{W}{\varphi(Q)\log V}
       \left(1-\frac{13\varphi(Q)}{160\log U}\right)\\
 &>\frac{147}{176}\frac{W}{\varphi(Q)L}
 >\frac45\frac{W}{\varphi(Q)L}.
\end{align*}
Here we used $\varphi(Q)\leq Q\leq L$.

Put $T=W/(\varphi(Q)L)$. If a divisor $d$ of $n$ has a
prime factor in common with $aQ$, no prime in $\mathcal P$
has $d\mid j$. For primes dividing $Q$ this follows from
the congruences preceding the lemma. If a prime $q\mid a$ also
divided $j$, it would divide $cp$; this is impossible because
$(c,a)=1$ and $p>|a|$. If $(d,aQ)=1$, the condition $d\mid j$
imposes one reduced residue class modulo $Qd$, since then
$p\equiv ac^{-1}\pmod d$ and $(Q,d)=1$.

For $d=m\leq\sqrt n$ with $(m,aQ)=1$, the interval Brun--Titchmarsh inequality
\cite[Theorem~2, equation~(1.10)]{MontgomeryVaughanSieve} therefore gives
\begin{equation}\label{two:eq:BT}
 \#\{p\in\mathcal P:m\mid j\}
 \leq\frac{2W}{\varphi(Q)\varphi(m)\log(W/(Qm))}.
\end{equation}
Here $(m,6)=1$, so $m\geq5$.
If $m\leq100$, then $\varphi(m)\geq4$, and
\[
 \log\frac W{Qm}
 \geq L-\log\frac{100Q}{\kappa}
 >L-\log(600Q)\geq\frac{3L}{4}.
\]
Thus \eqref{two:eq:BT} is at most $2T/3$.
If $m>100$, then $m$ is odd and $\varphi(m)\geq\sqrt m>10$.
The last elementary inequality follows by multiplying
$p^{e-1}(p-1)\geq p^{e/2}$ over odd prime powers dividing $m$.
Since $\varphi(m)$ is even, it is at least $12$. Also
\[
 \log\frac W{Qm}
 \geq\frac L2-\log\frac Q\kappa
 >\frac L2-\log(6Q)\geq\frac{3L}{8}.
\]
Hence \eqref{two:eq:BT} is at most $4T/9$. These positive lower
bounds for the logarithm also verify the hypothesis $W>Qm$
of Brun--Titchmarsh.

For $d=r\geq\sqrt n$, a direct count in its residue class gives
\[
 \#\{p\in\mathcal P:r\mid j\}
 \leq\frac{W}{Qr}+1.
\]
Dividing by $T$ and using $Q/\kappa<6Q\leq6L$ bounds this by
\[
 Le^{-L/2}+6L^2e^{-L}<\frac1{100}\qquad(L\geq60).
\]
Both terms decrease, and their values at $60$ prove the
inequality. Subtracting the two forbidden sets from
\eqref{two:eq:total} leaves more than
\[
 \left(\frac45-\frac23-\frac1{100}\right)T
 =\frac{37}{300}T>\frac{T}{10}
\]
primes. Finally,
\[
 \frac{T}{10\sqrt n}
 =\frac{\kappa\sqrt n}{10\varphi(Q)L}
 \geq\frac{3e^{L/2}}{160L^2}>1.
\]
The last expression increases for $L\geq60$, and the inequality
at $60$ follows already from $e^{30}>2^{30}$.

Since $b/c\geq3/2$, we have $p>U\geq9n/8>n+C$.
Also $p>R_F$ and $p>|a|,b$. The bound $n\geq100|a|$ gives
$|a|/b\leq n/200$, whence
\[
 \frac{3n}{4}-\frac n{200}<j
 \leq\frac{7n}{8}+\frac n{200}.
\]
These inequalities imply all the asserted bounds on $j$.
\end{proof}

\subsection{The half-integral case}\label{app:half-integral}

For an odd integer $a$, choose the reduced residue class
$\rho=\rho(a)\pmod{12}$ by
\[
 \rho\equiv a+2\pmod4,\qquad
 \rho\equiv
 \begin{cases}-a\pmod3,&3\nmid a,\\1\pmod3,&3\mid a.
 \end{cases}
\]
Then $(p-a)/2$ is coprime to $6$ whenever $p\equiv\rho\pmod{12}$.
For $a=1$, this is the class $11\pmod{12}$.
The small modulus permits a much sharper numerical bound than
\eqref{eq:explicit-threshold}.

\begin{lemma}\label{app:lem:half-primes}
Let $n\geq10^6$ and let $a$ be an odd integer with
$|a|\leq n/100$.  Put
\[
 \mathcal P=\{p\text{ prime}:3n/2<p\leq7n/4,
                         \ p\equiv\rho(a)\pmod{12}\}.
\]
Then
\[
 |\mathcal P|>\frac{547n}{10000\log n}>2.
\]
For every factorization $n=mr$ with $2\leq m\leq r$, there is
a prime $p\in\mathcal P$ for which
\[
 m\nmid (p-a)/2\quad\text{and}\quad r\nmid(p-a)/2.
\]
\end{lemma}

\begin{proof}
Write $L=\log n>13.8$, $U=3n/2$, and $V=7n/4$.
Ramar\'e--Rumely \cite[Theorems~1 and~2, p.~398]{RamareRumely} give
\[
 \max_{1\leq y\leq x}\left|\theta(y;12,\rho)-\frac y4\right|
 \leq\begin{cases}
 2.072\sqrt{x},&x\leq10^{10},\\
 0.004560x/4,&x\geq10^{10}.
 \end{cases}
\]
Apply this maximum bound with the common endpoint $V$, which
also handles the transition at $10^{10}$.  Since
$4.144\sqrt{7/4}<5.5$, we obtain
\[
 \frac{\theta(V;12,\rho)-\theta(U;12,\rho)}n
 \geq\begin{cases}
 1/16-5.5/\sqrt n,&V\leq10^{10},\\
 1/16-0.003990,&V\geq10^{10}.
 \end{cases}
\]
Both lower bounds are at least $0.057$ for $n\geq10^6$.
As $\log(7/4)<0.56$, it follows that
\[
 |\mathcal P|\geq\frac{0.057n}{\log V}
 >\frac nL\,0.057\frac{13.8}{13.8+0.56}
 =\frac nL\,\frac{57}{1000}\frac{345}{359}
 >\frac{547n}{10000L}.
\]

Put $j=(p-a)/2$.  If a positive integer $d$ has a prime factor
in common with $6a$, then no $p\in\mathcal P$ has $d\mid j$.
For factors $2,3$ this follows from $(j,6)=1$; if an odd prime
$q\mid a,d$, then $d\mid j$ would imply $q\mid p$, whereas
$q\leq|a|<p$.
For $(d,6a)=1$, the condition $d\mid j$ imposes one reduced
class modulo $12d$ on $p$.

It remains to consider $(d,6a)=1$. First suppose
$d=m\leq\sqrt n$. The interval Brun--Titchmarsh
inequality \cite[Theorem~2, equation~(1.10)]{MontgomeryVaughanSieve} gives
\begin{equation}\label{app:eq:half-badm}
 \#\{p\in\mathcal P:m\mid j\}
 \leq\frac{n}{8\varphi(m)\log(n/(48m))}.
\end{equation}
Its hypothesis $12m<n/4$ holds because $\sqrt n>48$.
Since $(m,6)=1$, either $m=5$ or $m\geq7$.
If $m=5$, the right side is
\[
 \frac{n}{32\log(n/240)}<\frac{0.052n}{L},
\]
because $\log240<5.49$ and
$13.8/[32(13.8-5.49)]<0.052$.
If $7\leq m\leq100$, then $\varphi(m)\geq6$, so the bound is
at most
\[
 \frac{n}{48\log(n/4800)}<\frac{0.0541n}{L},
\]
using $\log4800<8.48$ and
$13.8/[48(13.8-8.48)]<0.0541$.
If $m>100$, then $m$ is odd and
$\varphi(m)\geq\sqrt m>10$, as in the general bound. Since
$\varphi(m)$ is even, it is at least $12$.
Thus \eqref{app:eq:half-badm} is at most
\[
 \frac{n}{96(\frac12L-\log48)}<\frac{0.048n}{L},
\]
using $\log48<3.88$ and
$13.8/[96(6.9-3.88)]<0.048$.

For $d=r\geq\sqrt n$, the direct count in a residue class gives
\[
 \#\{p\in\mathcal P:r\mid j\}
 \leq\frac{n}{48r}+1\leq\frac{\sqrt n}{48}+1
 <\frac{0.00031n}{L}.
\]
The last inequality holds at $n=10^6$ because
\[
 \frac{L}{48\sqrt n}+\frac Ln
 <\frac{14}{48\cdot1000}+\frac{14}{10^6}<0.00031,
\]
and the left side decreases thereafter.  The union of the two
excluded sets therefore has fewer than
$(0.0541+0.00031)n/L<0.0547n/L$ primes.  This is smaller than
$|\mathcal P|$, and proves the lemma.
\end{proof}

The preceding estimate gives the following smaller threshold when $b=2$:
\begin{equation}\label{eq:half-threshold}
 N_2(a,C,F)=\left\lceil\max\{10^6,100|a|,2C,R_F\}\right\rceil,
\end{equation}
where $a$ is odd and $R_F$ is the largest rational prime ramified
in $F$, with $R_F=1$ when none is ramified.  Indeed, every prime
in $\mathcal P$ exceeds $n+C$ and $R_F$, and its special index
$j=(p-a)/2$ satisfies
\[
 7n/10<j<9n/10,\qquad \sqrt n<n-j<n/2.
\]
The local factors are tame and have degrees $j,n-j$.
Two distinct primes prove irreducibility.  For every factorization
$n=mr$, the lemma supplies a prime for which neither factor divides
$j$; Lemma~\ref{two:lem:group} therefore gives alternating
containment. Odd degrees have an odd inertia permutation.
The same threshold with $C=0$ applies to the exact
binomial classification for $s=a/2$.

\subsection{Polynomial weights}\label{sec:explicit-weights}

For Corollary~\ref{cor:polynomial-weights}, suppose the nonzero coefficients
agree for all $i\geq J$ with
\[
 a_i=\frac{P(i)}{(s+i)(i!)^r},\qquad
 s=a/b,\quad r\in\Z_{\geq0},\quad P(-s)\ne0.
\]
Write $P=A/D$, where $A\in\Z[T]$ and $D$ is a positive
integer. Put
\[
 d=\deg A,\qquad h=\max_i|[T^i]A|,\qquad
 K=b^d A(-a/b)\in\Z\setminus\{0\}.
\]
Write each modified coefficient $a_i=m_i/\ell_i$, $0\leq i<J$,
in lowest terms, with $\ell_i>0$. In \eqref{eq:explicit-threshold}, take
$C=0$ and enlarge $H$ to include
\[
 J,\ D,\ |K|,\ (d+2)^2,\ (d+1)h,
 \quad\max_{0\leq i<J}\{|m_i|,\ell_i\},
\]
where the last maximum is omitted if $J=0$.
Then the same threshold gives irreducibility and alternating
containment over $F$, and full symmetry for odd $n$.

Indeed the special index $j$ lies beyond the modified prefix.
Every coefficient away from $j$ is integral at $p$. The choice
of $H$ also makes the constant coefficient a unit, whether it
lies in the modified prefix or comes from $A(0)$.
At $j$, we have
$A(j)\equiv A(-a/b)\not\equiv0\pmod p$ because $p>|K|$,
so its coefficient has valuation $-1$. Only primes dividing
$A(n)$ can prevent the leading coefficient from being a unit.
Since
\[
 0<|A(n)|\leq(d+1)hn^d\leq n^{d+1},
\]
at most $d$ distinct primes above $n$ divide $A(n)$. Discard
them. More than $\sqrt n\geq10(d+2)$ primes were available
both in total and for each divisor-pair condition in
Lemma~\ref{two:lem:primes}. Thus at least two primes remain for
irreducibility, and at least one remains for every factor pair,
including the square-degree pair used in M\"uller's theorem.
The same group proof applies. No extra dependence on $r$ is
needed, since $p>n$ makes every $i!$ a unit at $p$.

\raggedbottom
\end{document}